\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Polarized Hessians and Homaloidality of Persistent Symmetric Tensors},pdfauthor={Adam Guetz}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Hess}{\operatorname{Hess}}

\newcommand{\Span}{\operatorname{Span}}
\newcommand{\boxt}{\mathbin{\boxtimes}}
\newcommand{\Nsp}{\mathcal N}

\newcommand{\PaperDOI}{\href{https://doi.org/10.5281/zenodo.22004539}{\nolinkurl{10.5281/zenodo.22004539}}}
\newcommand{\SoftwareDOI}{\href{https://doi.org/10.5281/zenodo.22004644}{\nolinkurl{10.5281/zenodo.22004644}}}

\title[Polarized Hessians and Homaloidality]{Polarized Hessians and Homaloidality\\of Persistent Symmetric Tensors}
\author[Adam Guetz]{Adam Guetz\textsuperscript{*}}
\thanks{\textsuperscript{*}Learned Response Labs. External-review preprint. See ``A note on process'' at the end of this document for how the results were produced and checked.}
\date{December 25, 2026}

\begin{document}

\begin{abstract}
Gharahi and Ottaviani characterized persistence of a symmetric tensor
$f\in\Sym^n\C^d$ by a polarized Hessian identity
$\det H_f(a_1,\ldots,a_{n-2})=P(a_1,\ldots,a_{n-2})^d$, with $P$ a nonzero
multilinear form, and stated that the ordinary Hessian condition
$\Hess f=\ell^{d(n-2)}$ is sufficient for persistence.  We show that the
implication runs the other way.  Every polarized Hessian certificate of a
persistent symmetric tensor of degree at least three over $\C$ is a nonzero
scalar multiple of a tensor power of one linear form.  Consequently the
Hessian of every persistent symmetric tensor is a power of a linear form,
which answers a question of Gharahi and Ottaviani, and every persistent
symmetric tensor is homaloidal, as they conjectured; for cubics this is
Mammana's theorem.  For $n\ge3$ and $d\ge2$, a persistent form in suitable
coordinates is $t^{n-1}s+t^ng(X/t)$ with $\det\nabla^2g$ a nonzero constant
and $\nabla g$ a polynomial automorphism.  The ordinary Hessian condition
alone does not imply persistence: a quartic in six variables has
$\Hess f=9t^{12}$ and fails the polarized condition, so it is not
persistent and the stated sufficiency fails.  We locate the error in the
argument of arXiv:2510.07404v1.  The polarized hypothesis cannot be weakened to the
ordinary one: homogenizing a recent five-variable counterexample of Meng and
Yang to the Hessian conjecture gives a form in seven variables whose Hessian
is a power of a linear form but which is not homaloidal.

For Kronecker products, a single factor whose normalized Hessian space is
simultaneously strictly triangularizable makes $f\boxt g$ persistent for every
persistent $g$, in every degree; for cubics this is due to Gharahi.  Under the
same triangularizability condition the normalized Hessian space of a form in
$d$ variables has dimension at most $\lfloor d^2/4\rfloor$, and for every
$d\ge2$ a persistent quartic attains this bound.
\end{abstract}

\maketitle

\section{Introduction}

Persistent tensors were introduced as a class adapted to the substitution
method and tensor-rank lower bounds \cite{GL24}.  In the symmetric setting
Gharahi and Ottaviani \cite{GO25} related persistence of
$f\in\Sym^n\C^d$, $n\ge3$, to its Hessian. Write $\nabla^2 f$ for the matrix of second derivatives and $\Hess f=\det(\nabla^2 f)$. Write $r=n-2$ and let $H_f(A)$
be the constant Hessian matrix of the quadric
$\partial_{a_1}\cdots\partial_{a_r}f$, for $A=(a_1,\ldots,a_r)$.  Their
Theorem~2 \cite{GO25} compares four conditions:
\begin{itemize}[leftmargin=2.3em]
\item[(a)] $\Hess f=\ell^{d(n-2)}$ for a nonzero linear form $\ell$;
\item[(b)] $f$ is persistent;
\item[(c)] $\det H_f(A)=P(A)^d$ for a nonzero multilinear form $P$ on
           $(\C^d)^r$;
\item[(d)] $\Hess f=g^d$ for a nonzero form $g$ of degree $n-2$,
\end{itemize}
and states $(a)\Rightarrow(b)\Leftrightarrow(c)\Rightarrow(d)$.  Remark~19
of \cite{GO25} asks whether $(b)\Rightarrow(a)$ holds in general.

This note shows that the implication between (a) and (b) runs the other
way.

\begin{enumerate}[label=(\Roman*),leftmargin=2.3em]
\item \emph{A counterexample} (Theorem~\ref{thm:counterexample}).  The
      quartic
      \[
       f=t^3z+t^2aw+\tfrac12\big((tx+ay)^2+t^2y^2\big)
      \]
      in six variables has $\Hess f=9t^{12}$, so it satisfies (a), but it is
      not persistent.  Hence \cite[Proposition~18]{GO25} and the implication
      $(a)\Rightarrow(b)$ of \cite[Theorem~2]{GO25} are false as stated.  The
      step that fails is the rank-one inference following equation~(26)
      of~\cite{GO25}.  Padding $f$ gives forms with the same properties for
      every $n\ge4$ and $d\ge6$ (Proposition~\ref{prop:padding}).
\item \emph{The fixed-form theorem} (Theorem~\ref{thm:fixed-form}).  Every
      polarized Hessian certificate of a persistent symmetric tensor of degree
      at least three over $\C$ is a nonzero scalar multiple of a tensor power
      $\ell^{\otimes(n-2)}$ of one linear form.  By restitution
      (Corollary~\ref{cor:hess-power}), $(b)\Rightarrow(a)$: the ordinary
      Hessian of every persistent symmetric tensor is a power of a linear
      form, which answers \cite[Remark~19]{GO25}.
\item \emph{Homaloidality} (Theorem~\ref{thm:homaloidal}).  Every persistent
      symmetric tensor is homaloidal: its polar map is birational.  This was
      conjectured in \cite[\S V.D]{GO25}.  For $n\ge3$ and $d\ge2$, a
      persistent form in suitable coordinates is $t^{n-1}s+t^ng(X/t)$, where $\det\nabla^2g$ is a
      nonzero constant and $\nabla g$ is a polynomial automorphism
      (Propositions~\ref{prop:normal-form} and~\ref{prop:normal-form-a}); for
      $2\le d\le5$ this normal form characterizes persistence
      (Theorem~\ref{thm:d-le-5}).  The polarized hypothesis cannot be
      replaced by (a): a form in seven variables built from an example of
      Meng and Yang \cite{MY26} satisfies (a) and is not homaloidal
      (Example~\ref{ex:keller}), which answers negatively the weaker question
      posed at the end of \cite[\S V.D]{GO25}.
\item \emph{A one-sided Kronecker criterion in every degree}
      (Theorem~\ref{thm:factorized}).  If the normalized Hessian space of $f$
      is simultaneously strictly triangularizable at some admissible base,
      then $f\boxt g$ is persistent for every persistent $g$ of the same
      degree.  With theorems of de Bondt \cite{dB15,dB09} this applies
      whenever one factor has dimension at most six, or at most seven for
      cubics (Corollary~\ref{cor:d-le-5} and Proposition~\ref{prop:d67}).
\end{enumerate}

The normalized Hessian space behind (IV) is the subject of
Sections~\ref{sec:jordan} and~\ref{sec:dimension}.  Jordan closure of this space can fail at
every admissible base even for a triangularizable cubic in six variables
(Proposition~\ref{prop:jc-fails}), and its dimension can exceed $d$: it is eight for a quartic
in six variables (Proposition~\ref{prop:dim-example}).  Under the triangularizability condition
of (IV) the dimension is at most $\lfloor d^2/4\rfloor$ (Theorem~\ref{thm:dim-bound}), so in
particular for every persistent form in at most six variables, and for every $d\ge2$ a
persistent quartic attains the bound (Proposition~\ref{prop:dim-sharp}).

\subsection*{Relation to earlier work}
Several cases were known.  For cubics a certificate is a linear form, so the
fixed form is automatic, and (a) and (b) are equivalent
\cite[Corollary~4]{GO25}.  For $d\le3$ in every degree, and for cubics with
$d=4$, \cite[Theorem~5]{GO25} gives normal forms, isobaric of weight $d-1$; for
these, the support condition (68) in the proof of \cite[Proposition~32]{G26}
makes every polarized Hessian anti-triangular, and the fixed form can be read
off.  Homaloidality of persistent cubics is Mammana's theorem
\cite[Theorem~31]{GO25}, and \cite[Theorem~4.4]{CRS08} and
\cite[\S V.D]{GO25} establish it for further families.  For Kronecker
products, Gharahi \cite{G26} gives the one-sided triangularizability criterion
for cubics \cite[Corollary~27]{G26}, the two-sided criterion in every degree
\cite[Theorem~30]{G26}, and a persistent cubic on $\C^{12}$ whose Kronecker
square is not persistent \cite[Proposition~35]{G26}, so Kronecker closure
fails in general for symmetric tensors; for unrestricted tensors a
counterexample is due to Shitov \cite{Sh26}.  Remark~34 of \cite{G26}
explains why the cubic one-sided argument does not directly extend to higher
degree; Theorem~\ref{thm:factorized} supplies that extension.  Beyond the
cases noted, we did not locate (I)--(IV) in the sources we checked; a search
does not establish absence.

The implication $(a)\Rightarrow(b)$ is restated as
\cite[Theorem~6(i)]{G26}, and is therefore false there as well.  The specific
uses of it in \cite{GO25,G26} survive by polarized arguments: the example
\cite[Example~28]{GO25} has polarized determinant $144\,p_2^4q_2^4$ in the
coordinates of its two polarization vectors, so it is persistent by (c); and
persistence of the isobaric forms of weight $d-1$ with nonvanishing Hessian,
for which \cite[Proposition~33]{GO25} and the proof of
\cite[Theorem~19]{G26} cite $(a)\Rightarrow(b)$, follows from
the support calculation \cite[(68)]{G26} in the proof of Proposition~32. Only zero indices in the polarization slots contribute to the reverse diagonal, so the polarized determinant is a nonzero constant times the product of the $d$-th powers of the zeroth coordinates. For the product in \cite[Theorem~19]{G26}, Lemma~11 there gives the distinguished weight and Proposition~18 gives the nonzero Hessian. This proves persistence by (c) and recovers Corollary~20 as well; compare \cite[Remark~33]{G26}.
One more use is the statement in \cite[Theorem~5]{GO25} that for $d\le3$ condition (a) implies
persistence.  The proof given there, in Theorems~21 and~22, starts from a persistent form, and
Corollary~23 there, which would give the converse, is stated without proof.  The statement is true, and
Proposition~\ref{prop:d-le-3} proves it directly.

\subsection*{Relation to the earlier version of this note}
An earlier version, \emph{Normalized Hessian Spaces and Kronecker Products of
Symmetric Persistent Tensors}, studied Kronecker products through the
normalized Hessian space.  Its criteria are kept in
Sections~\ref{sec:kronecker} and~\ref{sec:jordan}, and its questions are
answered here: the quartic rank-one question by Theorem~\ref{thm:fixed-form},
Jordan closure by Remark~\ref{rem:G2-JC}, which credits \cite{G26}, and
Proposition~\ref{prop:jc-fails}, and the dimension question by
Propositions~\ref{prop:dim-example}, \ref{prop:family}, \ref{prop:dim-small}
and~\ref{prop:dim-sharp} and Theorem~\ref{thm:dim-bound}.

\subsection*{Organization}
Section~\ref{sec:setup} fixes notation and proves that persistent forms are
exactly the certified ones.  Section~\ref{sec:counterexample}
gives the counterexample, Section~\ref{sec:fixed-form} the fixed-form theorem,
and Section~\ref{sec:homaloidal} homaloidality and the seven-variable example.
Sections~\ref{sec:kronecker}--\ref{sec:dimension} treat Kronecker products,
Jordan closure and the dimension of the normalized space.
Section~\ref{sec:computations} describes the computations, and
Appendix~\ref{app:small-d} gives the earlier proofs of two low-dimensional
cases of the Kronecker criterion.

\section{Polarized Hessians, certificates and normalized spaces}
\label{sec:setup}

Throughout, $V$ is a complex vector space of dimension $d$, $f\in\Sym^nV$ with
$n\ge3$, and $r=n-2$.  For $x_1,\ldots,x_n\in V$ the iterated directional
derivative $\Phi_f(x_1,\ldots,x_n)=\partial_{x_1}\cdots\partial_{x_n}f$ is a
symmetric $n$-linear form.  For $A=(a_1,\ldots,a_r)\in V^r$ let $H_f(A)$ be
the Hessian matrix of the quadric $\partial_{a_1}\cdots\partial_{a_r}f$; as a
bilinear form,
\[
 H_f(A)(v,w)=\Phi_f(a_1,\ldots,a_r,v,w),
\]
so $H_f(A)$ is multilinear in the $r$ slots and symmetric in all $n$
arguments.  Since $\partial_i\partial_jf$ is homogeneous of degree $r$,
restitution gives
\begin{equation}\label{eq:restitution}
 H_f(x,\ldots,x)=r!\,\big(\partial_i\partial_jf(x)\big)_{i,j},
 \qquad
 \det H_f(x,\ldots,x)=(r!)^d\,\Hess f(x).
\end{equation}

We recall the recursive definition of \cite[Definition~1]{GO25}.  A quadratic
form is \emph{persistent} if it is nonsingular.  For $n>2$, $f\in\Sym^nV$ is
persistent if it is concise and there is a hyperplane $S$ such that
$\partial_uf$ is persistent whenever $u\notin S$.

\begin{definition}[Certificate]\label{def:certificate}
A \emph{certificate} for $f$ is a nonzero multilinear form
$P:V^r\to\C$ such that
\begin{equation}\label{eq:certificate-intro}
 \det H_f(A)=P(A)^d,\qquad A\in V^r.
\end{equation}
We call $f$ \emph{certified} if it has a certificate.  A form is certified
if and only if it is persistent; this is
\cite[Theorem~2, (b)$\Leftrightarrow$(c)]{GO25}, and
Proposition~\ref{prop:certified} below gives a proof from the recursive
definition.  A certificate is determined by $f$ up to a $d$-th root of unity.
\end{definition}

\begin{definition}[Fixed-linear-form certificate]
We say that $f$ satisfies \emph{(a-multi)} if it has a certificate of the
form
\begin{equation}\label{eq:a-multi}
 P(a_1,\ldots,a_r)=c\,\ell(a_1)\cdots\ell(a_r)
\end{equation}
for some $0\neq c\in\C$ and $0\neq\ell\in V^*$.
\end{definition}

By \eqref{eq:restitution}, (a-multi) gives
$(r!)^d\Hess f=c^d\ell^{d(n-2)}$, which is condition (a) after absorbing the
constant into $\ell$.  Section~\ref{sec:counterexample} shows that the
converse fails, and Section~\ref{sec:fixed-form} that every persistent form
satisfies (a-multi).

\begin{definition}[Admissible base and normalized Hessian space]
Let $f$ be persistent with certificate $P_f$.  An \emph{admissible base tuple}
is $B=(b_1,\ldots,b_r)\in V^r$ with $P_f(B)\neq0$; then $H_f(B)$ is
invertible.  Set
\[
 G_f=H_f(B),\qquad
 M_f(A)=G_f^{-1}H_f(A),\qquad
 \lambda_f(A)=P_f(A)/P_f(B),
\]
\begin{equation}\label{eq:N-def}
 N_f(A)=M_f(A)-\lambda_f(A)I,
\end{equation}
and let the \emph{normalized Hessian space} be
$\Nsp_f(B)=\Span\{N_f(A):A\in V^r\}\subseteq\End(V)$.
\end{definition}

Since $H_f$ and $P_f$ are multilinear, so is $N_f$, and $\Nsp_f(B)$ is spanned
by the $d^r$ values at tuples of basis vectors.  We use four conditions on
$\Nsp_f(B)$:
\begin{itemize}[leftmargin=2.3em]
\item[(T)] $\Nsp_f(B)$ is simultaneously strictly triangularizable;
\item[(Nil)] every element of $\Nsp_f(B)$ is nilpotent;
\item[(TR)] every element of $\Nsp_f(B)$ has trace zero;
\item[(JC)] $XY+YX\in\Nsp_f(B)$ for all $X,Y\in\Nsp_f(B)$.
\end{itemize}
We make no base-independence claim for these conditions; the criteria below
are existential in the choice of an admissible base.

The equivalence quoted in Definition~\ref{def:certificate} is used
throughout, so we include a proof.  Write $D(A)=\det H_f(A)$; it is a
polynomial on $V^r$, homogeneous of degree $d$ in each slot and symmetric
under permutations of the slots.

\begin{proposition}[Persistence and certificates]\label{prop:certified}
A form $f\in\Sym^nV$, $n\ge3$, is persistent if and only if it is certified.
\end{proposition}

\begin{proof}
\emph{Certified forms are persistent.}  We induct on $n$.  Let $P$ be a
certificate and $P(A)\neq0$.  If $\partial_wf=0$ for some $w\neq0$, then
$H_f(A)w=0$, contradicting $\det H_f(A)=P(A)^d\neq0$; so the partial
derivatives of $f$ are linearly independent and $f$ is concise.  The linear
map $u\mapsto P(u,-,\ldots,-)$ has a proper kernel $K$ because $P\neq0$;
choose a hyperplane $S\supseteq K$.  For $u\notin S$, commutativity of
directional derivatives gives
$H_{\partial_uf}(a_2,\ldots,a_r)=H_f(u,a_2,\ldots,a_r)$, so
\[
 \det H_{\partial_uf}(a_2,\ldots,a_r)=P(u,a_2,\ldots,a_r)^d,
 \qquad P(u,-,\ldots,-)\neq0.
\]
For $n=3$ this says that the quadric $\partial_uf$ is nonsingular; for
$n\ge4$ it says that $\partial_uf$ is certified, hence persistent by
induction.  So $f$ is persistent.

\emph{Persistent forms are certified.}  If $d=1$, then $D$ is itself
multilinear and nonzero by the argument of step~(i), so assume $d\ge2$.

(i) \emph{Good tuples.}  By the recursive definition there is a hyperplane
$S_1$ such that $\partial_{a_1}f$ is persistent for $a_1\notin S_1$; for each
such $a_1$ a hyperplane $S_2(a_1)$ such that $\partial_{a_2}\partial_{a_1}f$
is persistent for $a_2\notin S_2(a_1)$; and so on down to quadrics.  Call
$(a_1,\ldots,a_k)$, $k\le r$, \emph{good} if
$a_i\notin S_i(a_1,\ldots,a_{i-1})$ for all $i\le k$; then
$\partial_{a_k}\cdots\partial_{a_1}f$ is persistent.  For a good $r$-tuple $A$ the quadric
$\partial_{a_r}\cdots\partial_{a_1}f$ is nonsingular, so $D(A)\neq0$.  The
good $k$-tuples are Zariski dense in $V^k$: if a polynomial $Q$ vanishes on
them, then for every good $(k-1)$-tuple $a'$ the polynomial $Q(a',-)$
vanishes off a hyperplane, hence identically, so the coefficients of $Q$ as
a polynomial in the last slot vanish on the good $(k-1)$-tuples, and $Q=0$
by induction on $k$.

(ii) \emph{One slot at a good point.}  Let $a'=(a_1,\ldots,a_{r-1})$ be good.
The cubic $g=\partial_{a_{r-1}}\cdots\partial_{a_1}f$ is persistent, so there
is a nonzero linear form $\lambda$ with $D(a',x)=\det H_g(x)\neq0$ whenever
$\lambda(x)\neq0$.  The zero set of the nonzero form $D(a',-)$ of degree $d$
therefore lies in the hyperplane $\lambda=0$, so each irreducible factor of
$D(a',-)$ is proportional to $\lambda$, and $D(a',-)=c\,\lambda^d$ with
$c\neq0$.

(iii) \emph{The generic point of the other slots.}  In coordinates
$x_1,\ldots,x_d$ of the last slot let $D_j(a')$ be the coefficient of
$x_j^d$ in $D(a',x)$ and, for $i\neq j$, let $c_{ij}(a')$ be that of
$x_j^{d-1}x_i$; put $c_{jj}=d\,D_j$.  By (ii), at a good $a'$ we have
$D_j=c\lambda_j^d$ and $c_{ij}=d\,c\,\lambda_j^{d-1}\lambda_i$ for all $i$, so
some $D_j$ is not the zero polynomial; fix such a $j$.  At every good $a'$
both sides of
\[
 d^d\,D_j(a')^{d-1}\,D(a',x)=L(a',x)^d,
 \qquad L(a',x)=\sum_ic_{ij}(a')\,x_i,
\]
equal $d^dc^d\lambda_j^{d(d-1)}\lambda(x)^d$.  Both sides are polynomials, so
by density the identity holds in $\C[a',x]$.

(iv) \emph{Gauss's lemma.}  Put $R=\C[a']$.  Since $c_{jj}=dD_j\neq0$, we
may write $L=e\,L_0$ with $0\neq e\in R$ and $L_0$ linear in $x$ with coprime
coefficients in $R$.  Then $L_0$ is irreducible in $R[x]$, since in any
factorization one factor has degree zero in $x$ and divides every
coefficient of $L_0$.  It divides no nonzero element of $R$, so it is prime
to $d^dD_j^{d-1}$, and the identity of (iii) gives $L_0^d\mid D$.  Comparing
degrees in $x$, $D=u\,L_0^d$ with $u\in R$, and $L_0\nmid u$.  Thus $L_0$ is
the only irreducible factor of $D$ that involves the last slot; it has
multiplicity exactly $d$ and degree one in that slot.

(v) \emph{Multilinearity.}  Since $D$ is symmetric in the slots, (iv) gives
for each slot $i$ an irreducible factor $Q_i$ of $D$, of degree one in slot
$i$ and of multiplicity $d$, which is the only irreducible factor of $D$
involving slot $i$.  Every irreducible factor of $D$ involves some slot, so
it is one of the $Q_i$ up to a scalar, and $D=P^d$, where $P$ is a scalar
times the product of the distinct $Q_i$ (up to scalars).  The degree of $P$
in slot $i$ is one, and $P$ is multihomogeneous because the factors of a
multihomogeneous polynomial are multihomogeneous.  So $P$ is a nonzero
multilinear form with $\det H_f=P^d$.
\end{proof}

The proof uses only the recursive definition.  Step~(iii) replaces the
appeal to general choices of the other slots in the proof
of~\cite[Theorem~2]{GO25} by an identity that holds on a dense set and hence
everywhere.

\section{A counterexample to the sufficiency of the Hessian condition}
\label{sec:counterexample}

\begin{theorem}\label{thm:counterexample}
In the coordinates $(t,z,a,w,x,y)$ of $\C^6$ let
\[
 f=t^3z+t^2aw+\tfrac12\big((tx+ay)^2+t^2y^2\big)\in\Sym^4\C^6.
\]
Then $\Hess f=9t^{12}$, $f$ is concise, and $f$ is not persistent.  In
particular $f$ satisfies condition (a) of \cite[Theorem~2]{GO25} and condition
(a) of \cite[Proposition~18]{GO25}, but neither (b) of the theorem nor (a$'$)
of the proposition.  Hence \cite[Proposition~18]{GO25} and the implication
$(a)\Rightarrow(b)$ of \cite[Theorem~2]{GO25} are false as stated.
\end{theorem}

\begin{proof}
\emph{The Hessian.}  Expand $\Hess f$ first along the row and column of
$z$, which contribute the factor $-(3t^2)^2$, then along those of $w$, which
contribute $-(t^2)^2$.  The remaining symmetric block in $(x,y)$ has entries
$t^2$, $ta$ and $a^2+t^2$ and determinant $t^4$.  Hence
$\Hess f=9t^{12}$.  Since $\Hess f\not\equiv0$, the partial derivatives of $f$
are linearly independent, so $f$ is concise.  Over $\C$,
$\Hess f=(9^{1/12}t)^{12}$ and $((n-2)!)^d\Hess f=576\,t^{12}=(576^{1/12}t)^{12}$,
so (a) of \cite[Theorem~2]{GO25} and (a) of \cite[Proposition~18]{GO25} hold.

\emph{The polarized determinant.}  For independent $u,v\in\C^6$ put
\[
 s=u_tv_t,\qquad \delta=u_av_t-u_tv_a.
\]
A direct expansion, organized as above (the paired entries in the $z$ and $w$
rows become $6s$ and $2s$), gives
\begin{equation}\label{eq:ce-det}
 \det H_f(u,v)=144\,s^4\,(4s^2-\delta^2)
 =144\,u_t^4v_t^4\,(2s-\delta)(2s+\delta).
\end{equation}
On the diagonal $\delta=0$ and $\det H_f(u,u)=576u_t^{12}=2^6\Hess f(u)$, in
accordance with \eqref{eq:restitution}.

\emph{Non-persistence.}  Fix $u$ with $u_t\neq0$.  As a polynomial in $v$,
\eqref{eq:ce-det} is $144u_t^4\,v_t^4\,h_2(v)\,h_3(v)$ with
\[
 h_2(v)=(2u_t-u_a)v_t+u_tv_a,\qquad h_3(v)=(2u_t+u_a)v_t-u_tv_a.
\]
The normals of $v_t$, $h_2$ and $h_3$ in the $(v_t,v_a)$-plane have pairwise
$2\times2$ minors $u_t$, $-u_t$ and $-4u_t^2$, all nonzero, so the quadric
$\partial_v\partial_uf$ is singular on three distinct hyperplanes of $v$.  Their
union lies in no single hyperplane, so there is no hyperplane $S'$ such that
$\partial_v(\partial_uf)$ is nonsingular for all $v\notin S'$: the cubic
$\partial_uf$ is not persistent.  The set $\{u:u_t\neq0\}$ lies in no
hyperplane, so for every hyperplane $S$ some $u\notin S$ has $\partial_uf$ not
persistent.  By \cite[Definition~1]{GO25}, $f$ is not persistent.  No
characterization theorem is used.

Finally, (a$'$) of \cite[Proposition~18]{GO25} would require
$\det H_f(u,v)=(\ell(u)\ell(v))^6$ for a linear form $\ell$; but by
\eqref{eq:ce-det} the irreducible factors of $\det H_f(u,v)$ occur with
multiplicities $4,4,1,1$, so it is not a sixth power.  For the same reason (c)
fails, in agreement with Proposition~\ref{prop:certified}.
\end{proof}

\begin{remark}[The inference after equation (26) of arXiv:2510.07404v1]\label{rem:where}
In the proof of \cite[Proposition~18]{GO25}, $G(u^{(1)},\ldots,u^{(n-2)})$ is
the left side of (a$'$), and condition (a) gives
$G(u,\ldots,u)=\ell(u)^{d(n-2)}$, equation~(26) there.  The next sentence
infers that $G$, viewed as a symmetric tensor, has rank one.  Equation~(26)
fixes only the image of $G$ under restitution, the multiplication map from
$\Sym^{n-2}(\Sym^d\C^d)$ to $\Sym^{d(n-2)}\C^d$, and this map has a kernel.  In
the example, $G-576\,s^6=-144\,s^4\delta^2$, and $\delta$ is alternating in
$(u,v)$, so this difference vanishes on the diagonal.
\end{remark}

\section{The fixed-form theorem}
\label{sec:fixed-form}

The argument has three steps: a lemma on symmetric trilinear forms, the
quartic case, and a contraction argument from quartics to all degrees.  The
first step of the cubic lemma, the identity $F(x)-F(y)=S(x+y,x-y,-)$ for the
quadratic map $F$, is the classical device behind injectivity of quadratic
maps with invertible Jacobian \cite{Wang80}.

\begin{lemma}[Cubic lemma]\label{lem:cubic}
Let $S$ be a symmetric trilinear form on $V$ such that
$\det S(x,-,-)=c\,\ell(x)^d$ with $c\neq0$ and $0\neq\ell\in V^*$.  Then there
is a unique $z\in V$ with $S(z,-,-)=\ell\otimes\ell$.
\end{lemma}

\begin{proof}
Let $F:V\to V^*$, $F(x)=S(x,x,-)$.  Its differential at $x$ is $2S(x,-,-)$,
which is invertible where $\ell(x)\neq0$.  Hence $F$ is dominant and the
coordinates of $F$ are algebraically independent.

For $x,y\in V$, $F(x)-F(y)=S(x+y,x-y,-)$.  If $F(x)=F(y)$ and $x\neq y$, then
$x-y$ is a nonzero kernel vector of $S(x+y,-,-)$, so $\ell(x+y)=0$.  In either
case $\ell(x)^2=\ell(y)^2$.  These are polynomial identities, so the same
holds for points with coordinates in any extension field of $\C$.

Let $x$ be the generic point, so $\C(V)=\C(x)$, and let $K_0=\C(F(x))$, which
is isomorphic to $\C(V^*)$.  Since $F$ is dominant between spaces of equal
dimension, $\C(x)/K_0$ is algebraic and finitely generated, hence finite, and
it is separable in characteristic zero.  Every $K_0$-embedding $\sigma$ of
$\C(x)$ into an algebraic closure sends $x$ to a point $y=\sigma(x)$ with
$F(y)=F(x)$, so $\sigma$ fixes $\ell(x)^2$.  An element of a finite separable
extension fixed by every embedding lies in the base field, so
$\ell^2=R\circ F$ with $R=A/B$, where $A,B\in\C[V^*]$ are coprime.  Thus
\[
 \ell^2\,B(F)=A(F)\quad\text{in }\C[V].
\]

Let $D$ be an irreducible component of $\{B(F)=0\}$.  If $D$ meets the open
set $\{\ell\neq0\}$, then $F$ is \'etale there, so the image of
$D\cap\{\ell\neq0\}$ has closure of dimension $d-1$; but $A(F)=\ell^2B(F)$
vanishes on $D$, so this image lies in $\{A=B=0\}$, which has codimension at
least two because $A$ and $B$ are coprime.  Hence every component of
$\{B(F)=0\}$ lies in $\{\ell=0\}$, and $B(F)=b\,\ell^m$, $A(F)=b\,\ell^{m+2}$
for some $b\in\C^\times$ and $m\ge0$.  If $m>0$, then
$b^2A(F)^m=B(F)^{m+2}$, and since $F$ is dominant, $b^2A^m=B^{m+2}$ with $B$
nonconstant; a prime factor of $B$ then divides $A$, contradicting
coprimality.  So $m=0$, $B(F)$ is constant, and by dominance $B$ is constant.

Now $A(F)=b\ell^2$.  Writing $A=\sum_kA_k$ in homogeneous components, $A_k(F)$
is homogeneous of degree $2k$, so $A_k(F)=0$ and hence $A_k=0$ for $k\neq1$.
Thus $A/b$ is linear on $V^*$: $(A/b)(\eta)=\eta(z)$ for a unique $z\in V$.
Then $S(x,x,z)=F(x)(z)=\ell(x)^2$ for all $x$, and polarizing gives
$S(z,-,-)=\ell\otimes\ell$.  For uniqueness, the map $z\mapsto S(z,-,-)$ is
injective: if $S(z',-,-)=0$ with $z'\neq0$, then $z'$ lies in the kernel of
every $S(x,-,-)$, and $\det S(x,-,-)\equiv0$, a contradiction.
\end{proof}

\begin{lemma}[Quartic step]\label{lem:quartic}
Let $f\in\Sym^4V$ be certified, $\det H_f(u,v)=p(u,v)^d$ with $p$ a nonzero
bilinear form.  Then $p=c\,\ell\otimes\ell$ for some $c\neq0$ and
$0\neq\ell\in V^*$.
\end{lemma}

\begin{proof}
Write $T=\Phi_f$, so $H_f(u,v)=T(u,v,-,-)$.

\emph{Symmetry type.}  Since $H_f(u,v)=H_f(v,u)$, $p(v,u)^d=p(u,v)^d$.  In
the polynomial ring, which is a domain, this forces $p(v,u)=\zeta p(u,v)$ for
one $d$-th root of unity $\zeta$, and applying it twice gives $\zeta^2=1$.  So
$p$ is symmetric or alternating.

\emph{The vector $z(u)$.}  Let $K=\{u:p(u,-)=0\}$.  For $u\notin K$, the
symmetric trilinear form $T(u,-,-,-)$ satisfies
$\det T(u,v,-,-)=p(u,v)^d$, with $p(u,-)\neq0$.  By
Lemma~\ref{lem:cubic} there is a unique $z(u)$ with
\begin{equation}\label{eq:zu}
 T(u,z(u),-,-)=p(u,-)\otimes p(u,-).
\end{equation}

\emph{Regularity.}  Evaluating one free slot of \eqref{eq:zu} at $v$ and using
symmetry of $T$ gives $H_f(u,v)\,z(u)=p(u,v)\,p(u,-)$, regarding $p(u,-)$ as
a vector via the standard pairing.  Where $p(u,v)\neq0$ the matrix $H_f(u,v)$
is invertible, so
\[
 z(u)=p(u,v)\,H_f(u,v)^{-1}p(u,-)
\]
is regular on $\{u:p(u,v)\neq0\}$.  As $v$ varies these open sets cover
$V\setminus K$, and by uniqueness the formulas agree; so $z$ is a regular map
on $V\setminus K$.

\emph{Rank at least two is impossible.}  Suppose $\operatorname{rank}p\ge2$.
Then $K$ has codimension $\operatorname{rank}p\ge2$, so each coordinate of $z$
extends to a polynomial on $V$, affine space being normal.  Uniqueness gives
$z(\lambda u)=\lambda z(u)$ for $\lambda\neq0$, so $z$ is linear, and
\eqref{eq:zu} holds for all $u$.  Replace $u$ by $u+v$ in \eqref{eq:zu},
subtract the equations at $u$ and at $v$, and evaluate the two free slots at
$(u,v)$:
\[
 T(u,z(v),u,v)+T(v,z(u),u,v)=p(u,u)p(v,v)+p(v,u)p(u,v).
\]
By full symmetry of $T$ and \eqref{eq:zu},
$T(u,z(v),u,v)=T(v,z(v),u,u)=p(v,u)^2$ and
$T(v,z(u),u,v)=T(u,z(u),v,v)=p(u,v)^2$.  Hence
\[
 p(v,u)^2+p(u,v)^2=p(u,u)p(v,v)+p(u,v)p(v,u).
\]
If $p$ is symmetric this reads $p(u,v)^2=p(u,u)p(v,v)$ for all $u,v$, which
fails for a pair with $p(u,u)=p(v,v)=1$ and $p(u,v)=0$, available since
$\operatorname{rank}p\ge2$.  If $p$ is alternating it reads $3p(u,v)^2=0$, so
$p=0$.  Both contradict the assumptions.

\emph{Conclusion.}  So $\operatorname{rank}p=1$, $p=\alpha\otimes\beta$, and
$p^{T}=\pm p$ forces $\beta$ proportional to $\alpha$.  Thus
$p=c\,\ell\otimes\ell$.
\end{proof}

To pass from quartics to all degrees we use a contraction argument from the
earlier version of this note.

\begin{theorem}[Veronese contraction lemma]\label{thm:veronese}
Fix $d$.  Suppose every certified quartic in $\Sym^4\C^d$ satisfies
(a-multi).  Then every certified form in $\Sym^m\C^d$, for every $m\ge3$,
satisfies (a-multi).
\end{theorem}

\begin{proof}
We induct on $m$.  The case $m=3$ is immediate because the certificate has one
slot; $m=4$ is the hypothesis.  Assume $m\ge5$, set $r=m-2\ge3$, and write
$P=P_f$.

Define the linear contraction map
\[
 \Phi:V\longrightarrow(V^*)^{\otimes(r-1)},\qquad
 \Phi(u)=\iota_uP=P(u,-,\ldots,-).
\]
Its kernel $K$ is a proper linear subspace because $P\neq0$.  For
$u\notin K$, commutativity of directional derivatives gives the exact matrix
identity
\[
 H_{\partial_u f}(v_2,\ldots,v_r)=H_f(u,v_2,\ldots,v_r).
\]
Hence $\partial_u f$ is certified and its certificate root is, up to a scalar
$d$-th root of unity, $\Phi(u)$.  By induction,
\begin{equation}\label{eq:Phi-veronese}
 \Phi(u)=c_u\,\ell_u^{\otimes(r-1)},\qquad u\notin K,
\end{equation}
for some $c_u\neq0$ and $\ell_u\neq0$.

We claim that all $\ell_u$ in \eqref{eq:Phi-veronese} are proportional.
Otherwise choose $u_1,u_2\notin K$ with independent $\ell_1,\ell_2$.
The affine line $u_1+t u_2$ meets the linear subspace $K$ in at most one point,
so choose $t\neq0$ with $u_t=u_1+t u_2\notin K$.  By linearity of $\Phi$,
\[
 c_t\ell_t^{\otimes p}
 =c_1\ell_1^{\otimes p}+t c_2\ell_2^{\otimes p},
 \qquad p=r-1\ge2.
\]
Restricting to the diagonal gives
\[
 a\ell_1(x)^p+b\ell_2(x)^p=e\ell(x)^p,
 \qquad abe\neq0.
\]
After absorbing $p$-th roots of $a,b$, the left side is $X^p+Y^p$ for
independent linear forms $X,Y$.  Over $\C$ this factors into $p\ge2$ distinct,
pairwise nonproportional linear factors, whereas the right side is a pure
$p$-th power.  Unique factorization gives a contradiction.

Thus the image of $\Phi$ is contained in the one-dimensional space
$\C\ell^{\otimes(r-1)}$ for a fixed $\ell$.  Since $V\setminus K$ spans $V$,
there is a linear form $c\in V^*$ with
\begin{equation}\label{eq:P-c-ell}
 P(u,v_2,\ldots,v_r)
 =c(u)\ell(v_2)\cdots\ell(v_r)
\end{equation}
for all arguments.

It remains to identify $c$ with $\ell$.  The determinant $\det H_f$ is symmetric
in the $r$ polarization slots, so for every $\sigma\in S_r$,
$(P\circ\sigma)^d=P^d$.  Since the polynomial ring is an integral domain,
$P\circ\sigma=\chi(\sigma)P$ for a character
$\chi:S_r\to\mu_d$.  Hence $P$ is either symmetric or alternating.  If it were
alternating, then $\iota_uP$ would be alternating in its $r-1\ge2$ remaining
slots, while \eqref{eq:P-c-ell} makes it symmetric; all contractions would
vanish, contradicting $P\neq0$.  Thus $P$ is symmetric.  Swapping the first two
slots in \eqref{eq:P-c-ell} gives
\[
 c(u)\ell(v)=c(v)\ell(u),
\]
so $c=\gamma\ell$ for some $\gamma\neq0$.  Therefore
$P=\gamma\ell^{\otimes r}$, which is (a-multi).
\end{proof}

\begin{theorem}[Fixed-form theorem]\label{thm:fixed-form}
Let $f\in\Sym^n\C^d$, $n\ge3$, be persistent.  Then every certificate of $f$
is a nonzero scalar multiple of a tensor power of one linear form:
\[
 P(a_1,\ldots,a_{n-2})=c\,\ell(a_1)\cdots\ell(a_{n-2}),
 \qquad c\neq0,\ 0\neq\ell\in(\C^d)^*.
\]
Equivalently, $f$ is persistent if and only if
$\det H_f(A)=c\prod_{i}\ell(a_i)^d$ for some $c\neq0$ and some nonzero linear
form $\ell$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:certified}, persistent forms are exactly the
certified ones.  For $n=3$ a certificate is a nonzero linear
form.  For $n=4$ this is Lemma~\ref{lem:quartic}.  Lemma~\ref{lem:quartic}
holds for every $d$, so the hypothesis of Theorem~\ref{thm:veronese} holds in
every dimension, and Theorem~\ref{thm:veronese} gives (a-multi) for all
$n\ge3$.  Since a certificate is determined up to a $d$-th root of unity,
every certificate has the stated form.  The converse direction is
Proposition~\ref{prop:certified}.
\end{proof}

\begin{remark}
The passage from quartics to all degrees can also be made directly.  Fixing
all but two slots of a certificate gives, where the slice is nonzero, a
certificate of a quartic, so every two-slot slice of $P$ has rank at most one.
Factor $P$ in the polynomial ring on all slots: its irreducible factors are
multihomogeneous, each slot enters exactly one factor, and an irreducible
factor involving two slots would, over the field of rational functions in the
other slots, remain irreducible by Gauss's lemma while having a rank-one
coefficient matrix in those two slots, which is impossible.  So $P$ is a
product of linear forms in separate slots, and invariance of $P^d$ under slot
permutations makes these forms proportional.
\end{remark}

\begin{corollary}\label{cor:hess-power}
If $f\in\Sym^n\C^d$, $n\ge3$, is persistent, then
$\Hess f=c'\ell^{d(n-2)}$ for some $c'\neq0$ and a nonzero linear form
$\ell$.  Thus $(b)\Rightarrow(a)$ in \cite[Theorem~2]{GO25}, which answers
\cite[Remark~19]{GO25}, while $(a)\not\Rightarrow(b)$ by
Theorem~\ref{thm:counterexample}.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:fixed-form},
$\det H_f(A)=c^d\prod_i\ell(a_i)^d$.  Setting all slots equal to $x$ and using
\eqref{eq:restitution} gives $(r!)^d\Hess f(x)=c^d\ell(x)^{dr}$.
\end{proof}

The fixed form also extends Theorem~\ref{thm:counterexample} to all degrees
$n\ge4$ in all dimensions $d\ge6$.

\begin{proposition}\label{prop:padding}
Let $n\ge4$ and $d\ge6$, put $r=n-2$, let $f_4$ be the quartic of
Theorem~\ref{thm:counterexample}, and let $h_1,\ldots,h_{d-6}$ be further
coordinates.  Then
\[
 F=t^{n-4}f_4+\tfrac12\,t^{n-2}\sum_{j=1}^{d-6}h_j^2\in\Sym^n\C^d
\]
has $\Hess F=(n-1)^2t^{dr}$ and is not persistent.  Hence condition (a) of
\cite[Theorem~2]{GO25} does not imply persistence for any $n\ge4$ and
$d\ge6$.
\end{proposition}

\begin{proof}
Since $\partial_zF=t^{n-1}$, the $z$-row and $z$-column of $\nabla^2F$ have
the single nonzero entry $(n-1)t^{r}$, in the $t$-position; expanding along
them contributes $-(n-1)^2t^{2r}$ and deletes the $t$-row and $t$-column.
Since $\partial_wF=t^{r}a$, the $w$-row and $w$-column then have the single
entry $t^r$, in the $a$-position; expanding contributes $-t^{2r}$ and deletes
$a$.  What remains is block diagonal: the $(x,y)$-block
$t^{n-4}\left(\begin{smallmatrix}t^2&ta\\ ta&a^2+t^2\end{smallmatrix}\right)$,
of determinant $t^{2r}$, and $t^rI_{d-6}$.  Hence
$\Hess F=(n-1)^2t^{2r}\,t^{2r}\,t^{2r}\,t^{r(d-6)}=(n-1)^2t^{dr}$.

Suppose $F$ were persistent.  By Corollary~\ref{cor:hess-power} and unique
factorization its fixed linear form is a multiple of $t$, so by
Theorem~\ref{thm:fixed-form} $\det H_F(A)=c\prod_it(a_i)^d$ with $c\neq0$.
Take $A=(e_t,\ldots,e_t,e_t+se_a,e_t-se_a)$, with $r-2$ copies of $e_t$.
Every $t$-coordinate in $A$ equals one, so $\det H_F(A)=c\neq0$ for every
$s$.  On the other hand
$\partial_{a_1}\cdots\partial_{a_r}=\partial_t^{r-2}(\partial_t^2-s^2\partial_a^2)$,
and $H_F(A)$ is obtained by applying this operator to the entries of
$\nabla^2F$, which are forms of degree $r$.  It sends $t^r$ to $r!$,
$t^{r-2}a^2$ to $-2(r-2)!\,s^2$, and every other monomial of degree $r$ to
zero.  So the $z$-row and $z$-column of $H_F(A)$ have the single entry
$(n-1)r!$, in the $t$-position; after deleting $t$, the $w$-row and
$w$-column have the single entry $r!$, in the $a$-position; and the remaining
block is diagonal with entries $r!$ (for $x$), $r!-2(r-2)!\,s^2$ (for $y$,
whose entry in $\nabla^2F$ is $t^r+t^{r-2}a^2$) and $r!$ (for each $h_j$),
the $(x,y)$-entry $t^{r-1}a$ being sent to zero.  So
\[
 \det H_F(A)=(n-1)^2(r!)^{d-1}\big(r!-2(r-2)!\,s^2\big),
\]
which vanishes at $s^2=r(r-1)/2$, a contradiction.
\end{proof}

For $n=4$ and $d=6$, $F=f_4$, and Theorem~\ref{thm:counterexample} proves
non-persistence directly from the definition.  Question~\ref{q:smallest}
remains open for $d=4$ and $d=5$.

\section{Homaloidality}\label{sec:homaloidal}

A form $f$ is \emph{homaloidal} if its polar map
$\nabla f:\PP(V)\dashrightarrow\PP(V^*)$ is birational
\cite[Definition~13]{GO25}.

\begin{theorem}\label{thm:homaloidal}
Every persistent $f\in\Sym^n\C^d$, $n\ge3$, is homaloidal.
\end{theorem}

\begin{proof}
Let $m=n-1$ and $F(x)=\Phi_f(x,\ldots,x,-)\in V^*$, with $m$ copies of $x$.
Then $F=(n-1)!\,\nabla f$, so $F$ and $\nabla f$ define the same projective
map, and $F$ is dominant because its Jacobian matrix is a multiple of the
Hessian matrix and $\Hess f\not\equiv0$ (Corollary~\ref{cor:hess-power}).  By
Theorem~\ref{thm:fixed-form} let $\det H_f(A)=c\prod_i\ell(a_i)^d$.

The form $\Phi_f(x_1,\ldots,x_m,-)$ is symmetric in its $m$ arguments, so it
factors through $\Sym^mV$.  In this commutative algebra
$x^m-y^m=(x-y)\prod_{\zeta}(x-\zeta y)$, the product over the $m$-th roots of
unity $\zeta\neq1$, of which there are $m-1=r$.  Hence
\[
 F(x)-F(y)=H_f\big(x-\zeta_1y,\ldots,x-\zeta_ry\big)\,(x-y).
\]

Let $\ell(x)\neq0$ and suppose $F(y)=F(x)$ with $y\neq x$.  The matrix above
is singular, so $\prod_i\ell(x-\zeta_iy)=0$, and $\ell(x)=\zeta\ell(y)$ for some
$\zeta\neq1$.  Put $y'=\zeta y$; then $F(y')=\zeta^mF(y)=F(x)$ and
$\ell(y')=\ell(x)$.  If $y'\neq x$, the same argument gives $\zeta'\neq1$
with $\ell(x)=\zeta'\ell(y')=\zeta'\ell(x)$, so $\ell(x)=0$, a contradiction.
Thus $y=\zeta^{-1}x$, and the fibre of $F$ through $x$ is $\{\zeta x:\zeta^m=1\}$.
If instead $F(y)=\kappa F(x)$ with $\kappa\neq0$, then $F(\kappa^{-1/m}y)=F(x)$,
so $y$ is proportional to $x$.  Hence the projective polar map is injective on
the dense open set $\{\ell\neq0\}$, so its generic fibre is one point; in
characteristic zero a dominant rational map $\PP^{d-1}\dashrightarrow\PP^{d-1}$
with this property is birational.
\end{proof}

For cubics this is Mammana's theorem \cite[Theorem~31]{GO25}, whose argument
is different.  The proof above uses the polarized fixed form, not only
condition (a), and the following shows that (a) alone does not suffice.  The
example answers negatively the question at the end of \cite[\S V.D]{GO25}:
\emph{if the Hessian of a homogeneous polynomial is a power of a linear form,
does it follow that the polynomial is homaloidal?}

\begin{proposition}\label{prop:keller-homog}
Let $g\in\C[x_1,\ldots,x_k]$ with $\Hess g=c\in\C^\times$ constant, let
$n\ge\max(3,\deg g)$, and let
\[
 F(z,t,x)=t^{n-1}z+t^n g(x/t)\in\Sym^n\C^{k+2}.
\]
Then $\Hess F=-(n-1)^2c\,t^{(k+2)(n-2)}$, and $F$ is homaloidal if and only if
$\nabla g:\C^k\to\C^k$ is birational.
\end{proposition}

\begin{proof}
In the variable order $(z,t,x)$ the $z$-row of the Hessian matrix is
$(0,(n-1)t^{n-2},0,\ldots,0)$, and the $x$-block is
$\nabla_x^2\big(t^ng(x/t)\big)=t^{n-2}(\nabla^2 g)(x/t)$.  Expanding along the
$z$-row and then the $z$-column gives
$\Hess F=-(n-1)^2t^{2(n-2)}\cdot t^{k(n-2)}c$.

On the dense open chart $t=1$ we have $\partial_zF=1$, and the polar map in the
affine chart of the target where the $z$-coordinate is $1$ is
\[
 (z,x)\longmapsto\big((n-1)z+h(x),\ \nabla g(x)\big),\qquad
 h(x)=\partial_t\big(t^ng(x/t)\big)\big|_{t=1}.
\]
Put $w=(n-1)z+h(x)$.  Then $\C(z,x)=\C(w,x)$, and $w$ is transcendental over
$\C(x)$, so the degree of the polar map, $[\C(w,x):\C(w,\nabla g(x))]$, equals
$[\C(x):\C(\nabla g(x))]$, the degree of $\nabla g$ (which is dominant since
$c\neq0$).  So $F$ is homaloidal if and only if $\nabla g$ is birational.
\end{proof}

\begin{example}\label{ex:keller}
Meng and Yang \cite[Theorem~6.1]{MY26} give the following integer polynomial
in $(x_1,x_2,y_1,y_2,y_3)$, of degree $14$.  With $u=1+x_1x_2$, let
\[
\begin{aligned}
 A&=y_1u^3+3x_1y_2u^2-x_1^3y_3,\\
 B&=y_1x_2^2u(4+3x_1x_2)+y_2\big(x_2+3x_1x_2^2(4+3x_1x_2)\big)
    +y_3(2x_1-3x_1^2x_2),\\
 \Psi&=A^2+13A+2B.
\end{aligned}
\]
Then $\Hess\Psi=128$ identically, and
\[
 \nabla\Psi(1,-\tfrac32,0,0,0)=\nabla\Psi(-1,\tfrac32,0,0,0)=(0,0,-\tfrac12,0,0).
\]  Take $g=\Psi$ and $n=14$ in
Proposition~\ref{prop:keller-homog}.  The form $F\in\Sym^{14}\C^7$ has
$\Hess F=-21632\,t^{84}$, a power of a linear form over $\C$.  The map
$\nabla\Psi:\C^5\to\C^5$ is \'etale, its Jacobian determinant being the
constant $128$.  A birational \'etale endomorphism of affine space is an open
immersion by Zariski's Main Theorem, hence injective; $\nabla\Psi$ is not
injective, so it is not birational, and $F$ is not homaloidal.  Both added
variables matter: $t$ homogenizes $\Psi$, while $z$, which enters only
through $t^{n-1}z$, gives $\Hess F=-(n-1)^2t^{84}\Hess\Psi$ and, in the chart $t=1$ after the
triangular change $w=(n-1)z+h(x)$ above, gives the polar map
$(w,x)\mapsto(w,\nabla\Psi(x))$, so that the ordinary Hessian condition holds while the
failure of injectivity of $\nabla\Psi$ survives in the polar map.

The quartic of Theorem~\ref{thm:counterexample} has the same shape:
$f=t^3z+t^4g_1(x/t)$ with $g_1=aw+\frac12\big((x+ay)^2+y^2\big)$ and
$\Hess g_1=-1$.  Here $\nabla g_1$ is invertible: writing
$(g_a,g_w,g_x,g_y)=\nabla g_1$, one recovers $a=g_w$, $y=g_y-ag_x$,
$x=g_x-ay$ and $w=g_a-yg_x$.  So that quartic is homaloidal, although it is not
persistent.
\end{example}

By Proposition~\ref{prop:keller-homog}, within this class of forms the
question of \cite[\S V.D]{GO25} becomes a question about gradients of
polynomials with constant nonzero Hessian determinant, the setting of the
Hessian conjecture; see \cite{MY26} for its status.

Every persistent form lies in this class.  The proof combines the fibres
found in the proof of Theorem~\ref{thm:homaloidal} with the argument of
Lemma~\ref{lem:cubic}.

\begin{proposition}[Normal form]\label{prop:normal-form}
Let $f\in\Sym^n\C^d$ be persistent, $n\ge3$, $d\ge2$, with fixed linear form
$\ell$ as in Theorem~\ref{thm:fixed-form}.  Then there is $z\in V$ with
$\ell(z)=0$ and $\partial_zf=\ell^{n-1}$.  Consequently, in linear
coordinates $(s,t,X)$, $X\in\C^{d-2}$, with $t=\ell$ and
$\partial_s=\partial_z$,
\[
 f=t^{n-1}s+t^n g(X/t)
\]
for a polynomial $g$ of degree at most $n$ with $\det\nabla^2g$ a nonzero
constant, and $\nabla g:\C^{d-2}\to\C^{d-2}$ is birational.
\end{proposition}

\begin{proof}
Let $m=n-1$, $t=\ell$ and $F(x)=\Phi_f(x,\ldots,x,-)$, as in the proof of
Theorem~\ref{thm:homaloidal}.

\emph{$t^m$ is a function of $F$.}  The proof of Theorem~\ref{thm:homaloidal}
shows that if $t(x)\neq0$ and $F(y)=F(x)$, then $y=\zeta x$ with $\zeta^m=1$.
It uses only polynomial identities and the vanishing of a determinant, so it
holds for points with coordinates in any field containing $\C$.  Let $x$ be
the generic point and $K_0=\C(F(x))$.  As in the proof of
Lemma~\ref{lem:cubic}, $F$ is dominant, $\C(x)/K_0$ is finite and separable,
and every $K_0$-embedding $\sigma$ of $\C(x)$ sends $x$ to a point $y$ with
$F(y)=F(x)$; since $t(x)\neq0$, $y=\zeta x$ and $\sigma$ fixes
$t(x)^m$.  Hence $t^m=R\circ F$ with $R=A/B$ and $A,B\in\C[V^*]$ coprime, and
$t^m\,B(F)=A(F)$ in $\C[V]$.

\emph{$R$ is linear.}  The Jacobian matrix of $F$ is a multiple of
$\nabla^2f$, whose determinant is a nonzero multiple of $t^{d(n-2)}$ by
Corollary~\ref{cor:hess-power}, so $F$ is \'etale on $\{t\neq0\}$.  The
argument of Lemma~\ref{lem:cubic}, with $\ell^2$ replaced by $t^m$, applies
verbatim: a component of $\{B(F)=0\}$ meeting $\{t\neq0\}$ would map into
$\{A=B=0\}$, which has codimension at least two, while $F$ is \'etale along
it; so $B(F)=b\,t^a$ and $A(F)=b\,t^{a+m}$ with $b\neq0$.  If $a>0$, then
$b^mA(F)^a=B(F)^{a+m}$, so $b^mA^a=B^{a+m}$ by dominance with $B$
nonconstant, and a prime factor of $B$ divides $A$, contradicting
coprimality.  So $a=0$ and $B$ is the constant $b$.  Since $A_k(F)$ is
homogeneous of degree $mk$ for each homogeneous component $A_k$ of $A$,
dominance gives $A_k=0$ for $k\neq1$, so $(A/b)(\eta)=\eta(z_0)$ for some
$z_0\in V$.  Then $t(x)^m=F(x)(z_0)=m!\,\partial_{z_0}f(x)$, and $z=m!\,z_0$
satisfies $\partial_zf=t^{n-1}$.

\emph{$t(z)=0$.}  Suppose $t(z)=\alpha\neq0$.  In coordinates $x=sz+y$ with
$y\in\ker t$ we have $t(x)=\alpha s$ and
$\partial_sf=\alpha^{n-1}s^{n-1}$, so $f=\alpha^{n-1}s^n/n+g_0(y)$ for a form
$g_0$ of degree $n$ on $\ker t$.  The Hessian matrix is block diagonal, and
its $y$-block $\nabla^2g_0$ is nonempty because $d\ge2$ and vanishes at $y=0$
because $n\ge3$.  So $\Hess f$ vanishes at $z$, whereas $\Hess f(z)$ is a
nonzero multiple of $t(z)^{d(n-2)}\neq0$.  Hence $t(z)=0$.

\emph{The normal form.}  Complete $z$ to a basis
$z,e,w_1,\ldots,w_{d-2}$ of $V$ with $t(e)=1$ and $t(w_i)=0$, and write
$x=sz+te+\sum_iX_iw_i$.  Then $\partial_sf=t^{n-1}$, so
$f=t^{n-1}s+h(t,X)$ for a form $h$ of degree $n$, and $h(t,X)=t^ng(X/t)$
with $g(X)=h(1,X)$.  The determinant expansion in the proof of
Proposition~\ref{prop:keller-homog}, which does not use the hypothesis on
$g$, gives $\Hess f=-(n-1)^2t^{d(n-2)}(\det\nabla^2g)(X/t)$ in these
coordinates.  By Corollary~\ref{cor:hess-power}, $\Hess f$ is a nonzero
constant times $t^{d(n-2)}$, so $\det\nabla^2g$ is a nonzero constant.
Finally $f$ is homaloidal by Theorem~\ref{thm:homaloidal}, so $\nabla g$ is
birational by Proposition~\ref{prop:keller-homog}.
\end{proof}

The converse fails: the quartic of Theorem~\ref{thm:counterexample} has this
form, with $\nabla g_1$ invertible (Example~\ref{ex:keller}), and is not
persistent.

The map $\nabla g$ of Proposition~\ref{prop:normal-form} is in fact a
polynomial automorphism, and the normal form can be characterized without
persistence.  The first step is Keller's theorem \cite{Kel39}; see also
\cite{BCW82}.  We include the short proof.  It needs no case of the Jacobian
conjecture, because birationality is assumed.

\begin{lemma}[Keller]\label{lem:keller-birational}
Let $\Phi:\C^k\to\C^k$ be a polynomial map with $\det J\Phi\in\C^\times$.  If $\Phi$ is
birational, it is a polynomial automorphism.
\end{lemma}

\begin{proof}
For $k=0$ there is nothing to prove.  Let $\psi=(A_1/B_1,\ldots,A_k/B_k)$ be the rational inverse,
with $A_i,B_i$ coprime.  Then $A_i(\Phi)=X_i\,B_i(\Phi)$ in $\C[X]$.  If $B_i$ is not constant, then
$B_i(\Phi)$ is not constant, because $\Phi$ is dominant; let $Z$ be an irreducible component of
its zero set, a hypersurface.  On $Z$ also $A_i(\Phi)=0$, so $\Phi(Z)\subseteq\{A_i=B_i=0\}$, which has
codimension at least two because $A_i,B_i$ are coprime.  But $\Phi$ is \'etale, hence has finite
fibres, so the closure of $\Phi(Z)$ has dimension $k-1$.  This contradiction shows that every $B_i$ is
constant, so $\psi$ is polynomial.  The identity $\psi\circ\Phi=\mathrm{id}$ holds on a dense open set,
hence identically, and $(\Phi\circ\psi-\mathrm{id})\circ\Phi=0$ with $\Phi$ dominant gives
$\Phi\circ\psi=\mathrm{id}$.
\end{proof}

\begin{proposition}[Normal form without persistence]\label{prop:normal-form-a}
Let $f\in\Sym^n\C^d$, $n\ge3$, $d\ge2$.  The following are equivalent.
\begin{enumerate}
\item[(i)] $\Hess f=c\,t^{d(n-2)}$ with $c\neq0$ and $0\neq t\in V^*$, and $f$ is homaloidal.
\item[(ii)] There are linear coordinates $(s,t,X)$, $X\in\C^{d-2}$, in which
 $f=t^{n-1}s+t^ng(X/t)$ with $\deg g\le n$ and $\nabla g:\C^{d-2}\to\C^{d-2}$ a polynomial
 automorphism.
\end{enumerate}
In particular, in Proposition~\ref{prop:normal-form} the map $\nabla g$ is a polynomial automorphism.
\end{proposition}

\begin{proof}
(ii)$\Rightarrow$(i).  The Jacobian determinant of a polynomial automorphism is a unit of
$\C[X]$, hence a nonzero constant, so $\det\nabla^2g=c_0\in\C^\times$.  Proposition~\ref{prop:keller-homog}
gives $\Hess f=-(n-1)^2c_0\,t^{d(n-2)}$, and $f$ is homaloidal because $\nabla g$ is birational.

(i)$\Rightarrow$(ii).  Let $m=n-1$ and $F=\Phi_f(x,\ldots,x,-)=(n-1)!\,\nabla f$.  Its Jacobian
matrix is a nonzero multiple of $\nabla^2f$, so $F$ is dominant and \'etale on $\{t\neq0\}$.

\emph{$t^m$ is a function of $F$.}  Since $[F]$ is birational, there are forms $\psi_0,\ldots,\psi_{d-1}$
on $V^*$ with $\psi(F(x))=\mu(x)\,x$ for a nonzero polynomial $\mu$.  Let $x$ be the generic point and
$K_0=\C(F(x))$; the extension $\C(x)/K_0$ is finite and separable.  A $K_0$-embedding $\sigma$ of
$\C(x)$ into an algebraic closure sends $x$ to $y$ with $F(y)=F(x)$; applying $\sigma$ to
$\psi_i(F(x))x_j=\psi_j(F(x))x_i$ gives $\mu(x)(x_iy_j-x_jy_i)=0$, so $y=\kappa x$, and
$F(y)=\kappa^mF(x)=F(x)\neq0$ gives $\kappa^m=1$.  Hence $\sigma$ fixes $t(x)^m$, and
$t^m=A(F)/B(F)$ with $A,B$ coprime.

\emph{The direction $z$.}  The rest of the proof of Proposition~\ref{prop:normal-form} uses only
condition~(a): the divisor argument (which uses that $F$ is \'etale on $\{t\neq0\}$) makes $B$
constant and $A$ linear, giving $z$ with $\partial_zf=t^{n-1}$; the splitting argument
gives $t(z)=0$, because $\Hess f(z)$ is a nonzero multiple of $t(z)^{d(n-2)}$; and the block
expansion gives $f=t^{n-1}s+t^ng(X/t)$ with $\det\nabla^2g\in\C^\times$.  Since $f$ is homaloidal,
$\nabla g$ is birational by Proposition~\ref{prop:keller-homog}, and Lemma~\ref{lem:keller-birational}
makes it an automorphism.  For the last sentence, persistent forms satisfy (i) by
Corollary~\ref{cor:hess-power} and Theorem~\ref{thm:homaloidal}.
\end{proof}

For $d=2$ the map $\nabla g$ is the identity of $\C^0$.  The quartic of
Theorem~\ref{thm:counterexample}, and every padded form of Proposition~\ref{prop:padding}, satisfy
(i) and (ii) without being persistent: in the latter $g=g_1+\tfrac12\sum_jh_j^2$, whose gradient
is $(\nabla g_1,h)$.  In at most five variables, however, the normal form characterizes persistence.

\begin{theorem}[Dimensions at most five]\label{thm:d-le-5}
Let $f\in\Sym^n\C^d$ with $n\ge3$ and $2\le d\le5$.  The following are equivalent.
\begin{enumerate}
\item $f$ is persistent.
\item $\Hess f=c\,t^{d(n-2)}$ with $c\neq0$, $t\neq0$, and $f$ is homaloidal.
\item In some linear coordinates $f=t^{n-1}s+t^ng(X/t)$ with $\det\nabla^2g\in\C^\times$.
\item $\Hess f=c\,t^{d(n-2)}$ with $c\neq0$, $t\neq0$, and $\partial_zf=t^{n-1}$ for some $z\in V$.
\end{enumerate}
In that case there are coordinates, ordered $(t,X,s)$, in which $\nabla^2f$ and every polarized
Hessian $H_f(A)$ vanish below the antidiagonal, and at every admissible base $B$ every element of
$\Nsp_f(B)$ is strictly lower triangular.  In particular (T) holds at every admissible base.
\end{theorem}

\begin{proof}
(1)$\Rightarrow$(2) is Corollary~\ref{cor:hess-power} with Theorem~\ref{thm:homaloidal};
(2)$\Rightarrow$(3) is Proposition~\ref{prop:normal-form-a}.  (3)$\Rightarrow$(4): $\partial_sf=t^{n-1}$
and Proposition~\ref{prop:keller-homog}.  (4)$\Rightarrow$(3): the splitting argument in the proof of
Proposition~\ref{prop:normal-form} gives $t(z)=0$ from (a) alone, and the block expansion gives the
normal form with $\det\nabla^2g$ a nonzero constant.

(3)$\Rightarrow$(1).  Put $k=d-2\le3$ and $r=n-2$.  If $\deg g\ge3$ (so $k\ge2$), de Bondt's theorem
\cite[Theorem~2.1]{dB15} gives $T\in\mathrm{GL}_k(\C)$ such that $\nabla^2(g(TX))$ vanishes below the
antidiagonal.  If $\deg g\le2$, $\nabla^2g$ is a constant nonsingular symmetric matrix, and a
congruence makes it antidiagonal.  Replace $X$ by $TX$, a linear change of the coordinates of $f$.
The product of the antidiagonal entries of $\nabla^2g$ is $\pm\det\nabla^2g$, a nonzero constant, so
each antidiagonal entry is a nonzero constant $c_i$.  In the order $(t,X,s)$ the $s$-row of
$\nabla^2f$ is $((n-1)t^r,0,\ldots,0)$, the $X$-rows vanish in the $s$-column, and the $X$-block is
$t^r(\nabla^2g)(X/t)$; so $\nabla^2f$ vanishes below the antidiagonal and its antidiagonal entries are
$(n-1)t^r$, $c_1t^r,\ldots,c_kt^r$, $(n-1)t^r$.  Polarization sends the zero form to zero and $t^r$
to $r!\prod_jt(a_j)$, so $H_f(A)$ vanishes below the antidiagonal with antidiagonal entries
$(n-1)r!\prod_jt(a_j)$, $c_ir!\prod_jt(a_j)$, $(n-1)r!\prod_jt(a_j)$.  Hence
$\det H_f(A)=\pm(n-1)^2(r!)^d\big(\prod_ic_i\big)\prod_jt(a_j)^d$, which is the $d$-th power of a
nonzero multiple of $\prod_jt(a_j)$, and $f$ is persistent by Proposition~\ref{prop:certified}.

For the last statement let $J$ reverse the order of the rows.  Then $JH_f(A)$ is lower triangular
with diagonal entries $\kappa_i\prod_jt(a_j)$, where the $\kappa_i\neq0$ do not depend on $A$.  For an
admissible base $B$, $H_f(B)^{-1}H_f(A)=(JH_f(B))^{-1}(JH_f(A))$ is lower triangular with every
diagonal entry $\prod_jt(a_j)/\prod_jt(b_j)=\lambda_f(A)$, so $N_f(A)$ is strictly lower triangular.
\end{proof}

\begin{remark}[Range and explicit forms]\label{rem:d-le-5-range}
For $n=3$, condition (a) alone already implies persistence in every dimension
\cite[Corollary~4]{GO25}.  For $n\ge4$ and $d\ge6$ the padded forms of
Proposition~\ref{prop:padding} satisfy condition (2) of Theorem~\ref{thm:d-le-5} and are not
persistent, so the equivalence of (1) and (2) fails there.  For $d=4,5$,
Question~\ref{q:smallest} asks exactly whether (a) forces homaloidality, equivalently a direction
$z$ with $\partial_zf=t^{n-1}$.  Integrating the antidiagonal shape and absorbing affine terms by a
shear of $s$ and quadratic cross terms by shears of $X$, every persistent form with $d=4$ or $d=5$
is equivalent to, respectively,
\[
\begin{aligned}
 &t^{n-1}s+t^{n-2}xy+t^np(x/t)\quad\text{or}\\
 &t^{n-1}s+t^{n-2}\big(xz+\tfrac12y^2\big)+t^{n-1}y\,q(x/t)+t^np(x/t),
\end{aligned}
\]
with $p$ of degree at most $n$ starting in degree three and $q$ of degree at most $n-1$ starting in
degree two; conversely all such forms are persistent.  No uniqueness of orbits is claimed.
\end{remark}

In at most three variables, condition (a) needs no companion.  This is stated in
\cite[Theorem~5]{GO25}; we include a proof, for the reason given in the introduction.

\begin{proposition}[Two and three variables]\label{prop:d-le-3}
Let $f\in\Sym^n\C^d$ with $n\ge3$ and $2\le d\le3$, and let $\Hess f=c\,t^{d(n-2)}$ with $c\neq0$ and
$0\neq t\in V^*$.  Then $f$ is persistent.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:d-le-5} it is enough to find linear coordinates in which $f=t^{n-1}s$ for $d=2$,
or $f=t^{n-1}s+\lambda t^{n-2}x^2$ with $\lambda\neq0$ for $d=3$.  We take $t$ as one coordinate and set
$t=1$.  Euler's relations then express $\Hess f$ through the remaining variables.

\emph{Two variables.}  Let $h(x)=f(1,x)$, of degree $N\le n$ with leading coefficient $a$.  At $t=1$ we have
$\Hess f=(n-1)E$ with $E=n\,hh''-(n-1)(h')^2$, so $E$ is a nonzero constant and $N\ge1$.  If $N\ge2$, the
coefficient of $x^{2N-2}$ in $E$ is $N(N-n)a^2$, so $N=n$.  Translate $x$ so that $h$ has no term
$x^{n-1}$.  Since $E\neq0$, $h$ has a next term $a_kx^k$ with $a_k\neq0$ and $k\le n-2$, and the
coefficient of $x^{n+k-2}$ in $E$ is $n(n-k)(n-k-1)\,a\,a_k\neq0$, although $n+k-2\ge1$.  This is a contradiction.
So $N=1$, and $f=t^{n-1}s$ with a linear form $s$ independent of $t$.

\emph{Three variables.}  Let $h(x,y)=f(1,x,y)$ and, for any polynomial $h$ in $x,y$,
\[
 E(h)=n\,h\,(h_{xx}h_{yy}-h_{xy}^2)-(n-1)(h_x^2h_{yy}-2h_xh_yh_{xy}+h_y^2h_{xx}).
\]
At $t=1$ we have $\Hess f=(n-1)E(h)$, so $E(h)$ is a nonzero constant $e$, also after an affine change of
$x,y$, with another $e$.  Hence no affine form divides $h$, because $E(h)$ would vanish on its zero
line, and $h$ is not a polynomial in a single affine form, because $E(h)$ would be zero.  Call this~($*$).

Give $x$ and $y$ real weights $\alpha$ and $\beta$, not both zero.  Let $p$ be the sum of the terms of $h$ of the
largest weight $w$.  The part of $E(h)$ of weight $3w-2(\alpha+\beta)$ is $E(p)$, and all other terms have
smaller weight.  So $E(p)=0$ if $3w>2(\alpha+\beta)$, and $E(p)=e$ if $3w=2(\alpha+\beta)$; the case
$3w<2(\alpha+\beta)$ does not occur.
\begin{enumerate}
\item[(1)] If $E(p)=0$ and $0,\alpha,\beta$ are distinct, then $p$ is a monomial.  The form $P=t^np(x/t,y/t)$
has vanishing Hessian, so $\partial_vP=0$ for some $v\neq0$: this holds for forms in at most four variables, by Gordan
and Noether (see \cite[Section~2.2]{CRS08}).  The space of these $v$ is stable under the torus that acts on $x$ and $y$
with the weights $\alpha$ and $\beta$, because $P$ is an eigenvector.  The weights of the coordinate vectors are distinct, so
one of the coordinate vectors is such a $v$.  So $P$ depends on two of the variables only, and as it is homogeneous for the degree
and for the weights, it is a monomial.
\item[(2)] If $E(p)=e$, then three exponents $(i,j)$ of $p$, possibly repeated, add up to $(2,2)$.  They lie on the line
$\alpha i+\beta j=w$.  So they form one of the sets $\{(0,0),(1,1)\}$, $\{(0,0),(2,2)\}$, $\{(2,0),(0,1)\}$ and
$\{(0,2),(1,0)\}$, and the line is $i=j$, $i+2j=2$ or $2i+j=2$.
\end{enumerate}

\emph{Suppose that $t$ divides $f$}, so $N=\deg h<n$.  By ($*$) $N\ge2$.  Let $h_N$ be the form of the highest degree.  With the weights
$(1,1)$ we get $E(h_N)=0$, since $3N>4$.  Euler's relations for the binary form $h_N$ give
$E(h_N)=\frac{N-n}{N-1}\,h_N\Hess h_N$.  So $\Hess h_N=0$, and $h_N=\lambda x^N$ after a linear change of $x,y$.
By ($*$) $y$ occurs in $h$.  Raise the weight of $y$ from $1$, with weight $1$ for $x$, until the leading part $p$ is no longer
$\lambda x^N$.  This happens at a weight larger than $1$.  Then $p$ is not a monomial, so $E(p)=e$ by~(1), and by~(2) the
point $(N,0)$ lies on the line $i+2j=2$.  So $N=2$, the weight is $2$, and $h=\lambda x^2+\mu y+\nu x+\kappa$ with $\mu\neq0$ by ($*$).  This
is the claim, with $s=\mu y+\nu x+\kappa t$.

\emph{Suppose that $t$ does not divide $f$}, so $\deg h=n$.  We derive a contradiction.  Choose coordinates such that $x$ divides the
top form $h_n$, exactly $m\ge1$ times.  Then $x^my^{n-m}$ occurs in $h$, and all terms of degree $n$ have $j\le n-m$.  Suppose that some
term of $h$ has $j>n-m$.  Raising the weight of $y$ from $1$ as before, we reach a weight larger than $1$ at which $p$ contains
$x^my^{n-m}$ and another monomial.  By~(1) and~(2) the point $(m,n-m)$ lies on $i+2j=2$, so $m=2n-2>n$, a contradiction.  So
the terms with the largest $j$ are $y^kr(x)$ with $k=n-m$ and $\deg r=m$, and $k\ge1$ by ($*$).  With the weights $(0,1)$ we get
$0=E(y^kr)=-k\,y^{3k-2}r\,\bigl(m\,rr''-(m-1)(r')^2\bigr)$, since $3k>2$.  At a root of $r$ of multiplicity $\ell$ the lowest terms give
$m\ell(\ell-1)=(m-1)\ell^2$, so $\ell=m$, and $r$ is a constant times $x^m$ after a translation of $x$.  By ($*$) $x$ does not divide $h$, so some
term has $i<m$.  Give $x$ the weight $-\sigma$ and $y$ the weight $1$, and raise $\sigma$ from $0$ until $p$ is not a
monomial.  Then $\sigma>0$, $E(p)=e$ by~(1), and by~(2) the point $(m,n-m)$ lies on $i=j$.  So $n=2m$, $m\ge2$, and $p=q(xy)$ with $\deg q=m$.
But with $z=xy$,
\[
 E(q(z))=-q'\,\bigl(n\,qq'+2n\,z\,qq''-2(n-1)\,z\,(q')^2\bigr)
\]
is a nonzero constant only if $q'$ is constant, a contradiction.
\end{proof}

\section{Kronecker products and a one-sided criterion}\label{sec:kronecker}

For $f\in\Sym^nV$ and $g\in\Sym^nW$, the Kronecker product
$f\boxt g\in\Sym^n(V\otimes W)$ is defined as in \cite[Definition~9]{G26}.
For decomposable polarization vectors $U^{(i)}=v^{(i)}\otimes w^{(i)}$,
$1\le i\le r$, one has \cite[Lemma~29]{G26}
\begin{equation}\label{eq:decomp-H}
 H_{f\boxt g}(U^{(1)},\ldots,U^{(r)})
 =\frac1{n!}\,H_f(v^{(1)},\ldots,v^{(r)})
        \boxt H_g(w^{(1)},\ldots,w^{(r)}),
\end{equation}
where the right-hand side is an ordinary matrix Kronecker product.  For
persistent $f$ and $g$ this gives
\begin{equation}\label{eq:decomp-det}
 \det H_{f\boxt g}(U^{(1)},\ldots,U^{(r)})
 =\Big[\frac1{n!}P_f(v^{(1)},\ldots,v^{(r)})P_g(w^{(1)},\ldots,w^{(r)})\Big]^{d_1d_2},
\end{equation}
and the bracket extends by the universal property of the tensor product to a
unique multilinear form
\begin{equation}\label{eq:Ph-def}
 P_{f\boxt g}:(V\otimes W)^r\longrightarrow\C,
\end{equation}
the \emph{candidate root}.  The universal property extends the candidate
root, not the determinant identity: the two sides of
\eqref{eq:decomp-det} are equal on the Segre variety in each slot, and their
difference may lie in its ideal.  Proposition~10 of \cite{G26v1} deduced the global identity from the decomposable one; that
argument extends only the root.  The second version of \cite{G26} shows that
the global identity fails for a persistent cubic on $\C^{12}$, the
obstruction occurring at a nondecomposable tensor \cite[Proposition~35 and
Remark~37]{G26}.  What does extend is the matrix identity.

\begin{lemma}[Global matrix expansion]\label{lem:matrix-expansion}
Let $h=f\boxt g$.  For arbitrary
$U^{(i)}\in V\otimes W$, choose finite decompositions
\[
 U^{(i)}=\sum_{a_i}v^{(i)}_{a_i}\otimes w^{(i)}_{a_i}.
\]
For a multi-index $\alpha=(a_1,\ldots,a_r)$ put
\[
 A_\alpha=(v^{(1)}_{a_1},\ldots,v^{(r)}_{a_r}),\qquad
 C_\alpha=(w^{(1)}_{a_1},\ldots,w^{(r)}_{a_r}).
\]
Then
\begin{equation}\label{eq:global-matrix-expansion}
 H_h(U^{(1)},\ldots,U^{(r)})
 =\frac1{n!}\sum_\alpha H_f(A_\alpha)\boxt H_g(C_\alpha).
\end{equation}
\end{lemma}

\begin{proof}
Equation \eqref{eq:decomp-H} holds on a decomposable choice in each slot.
Both sides of \eqref{eq:global-matrix-expansion} are multilinear separately in
each $U^{(i)}$, so expanding each chosen decomposition gives the result.
No determinant is taken in this step.
\end{proof}

The next lemma shows that triangularizability of one factor already forces
the fixed form, independently of Section~\ref{sec:fixed-form}.

\begin{lemma}[One triangular factor]\label{lem:one-triangular}
Let $f\in\Sym^nV$ be persistent and suppose $\Nsp_f(B)$ satisfies (T) at an
admissible base $B$.  Then $f$ satisfies (a-multi).
\end{lemma}

\begin{proof}
In a basis in which every $N_f(A)$ is strictly upper triangular, the first
basis vector $x$ satisfies $N_f(A)x=0$ for all $A$, that is,
$H_f(A)x=\lambda_f(A)\,G_fx$.  Pairing with $v\in V$ gives
\[
 \Phi_f(a_1,\ldots,a_r,v,x)=\lambda_f(A)\,L(v),\qquad L(v)=v^{T}G_fx,
\]
and $L\neq0$ because $G_f$ is invertible and $x\neq0$.  The left side is
symmetric in $a_1,\ldots,a_r,v$.  Exchanging $v$ and $a_i$ gives
$\lambda_f(\ldots,a_i,\ldots)L(v)=\lambda_f(\ldots,v,\ldots)L(a_i)$.  Choose
$e$ with $L(e)=1$, put $v=e$, and repeat for $i=1,\ldots,r$:
$\lambda_f(A)=\lambda_f(e,\ldots,e)\prod_iL(a_i)$.  Here
$\lambda_f(e,\ldots,e)\neq0$, since otherwise $\lambda_f\equiv0$, contradicting
$\lambda_f(B)=1$.  So $P_f=P_f(B)\lambda_f=c\prod_iL(a_i)$ with $c\neq0$.
\end{proof}

\begin{theorem}[One-sided criterion]\label{thm:factorized}
Let $f\in\Sym^nV$ and $g\in\Sym^nW$ be persistent, $n\ge3$.  If, at some
admissible base $B$, $\Nsp_f(B)$ is simultaneously strictly triangularizable,
then $f\boxt g$ is persistent.  No hypothesis is placed on $g$ beyond
persistence.
\end{theorem}

\begin{proof}
Write $d_1=\dim V$, $d_2=\dim W$, $D=d_1d_2$; fix an admissible base $C$ for
$g$, and let $U^{(1)},\ldots,U^{(r)}\in V\otimes W$ be arbitrary, with
decompositions as in Lemma~\ref{lem:matrix-expansion}.  Factoring the base
Hessians in \eqref{eq:global-matrix-expansion} gives
\begin{equation}\label{eq:Xi-factor}
 H_{f\boxt g}(U)=\frac1{n!}(G_f\boxt G_g)\,\Xi(U),\qquad
 \Xi(U)=\sum_\alpha M_f(A_\alpha)\boxt M_g(C_\alpha).
\end{equation}
In a basis of $V$ in which every $N_f(A)$ is strictly upper triangular,
$M_f(A)=\lambda_f(A)I+N_f(A)$ is upper triangular with diagonal entries
$\lambda_f(A)$, so $\Xi(U)$ is block upper triangular with $d_1$ identical
diagonal blocks
\begin{equation}\label{eq:Y-def}
 Y=\sum_\alpha \lambda_f(A_\alpha)M_g(C_\alpha),
 \qquad \det\Xi(U)=\det(Y)^{d_1}.
\end{equation}

By Lemma~\ref{lem:one-triangular}, $P_f=c\,\ell^{\otimes r}$.  Since $B$ is
admissible, $\ell(b_i)\neq0$; define $\widehat\ell_i(v)=\ell(v)/\ell(b_i)$, so
that $\lambda_f(a_1,\ldots,a_r)=\prod_i\widehat\ell_i(a_i)$, and set
\begin{equation}\label{eq:Wi}
 W^{(i)}=\sum_{a_i}\widehat\ell_i(v^{(i)}_{a_i})w^{(i)}_{a_i}\in W.
\end{equation}
By multilinearity of $M_g$, $Y=M_g(W^{(1)},\ldots,W^{(r)})$.  Since $P_g$ is a
certificate, $\det Y=\lambda_g(W^{(1)},\ldots,W^{(r)})^{d_2}$, and therefore
$\det\Xi(U)=\lambda_g(W)^D$.

On the other hand, by the multilinear extension defining $P_{f\boxt g}$,
\[
\begin{aligned}
 P_{f\boxt g}(U)&=\frac1{n!}\sum_\alpha P_f(A_\alpha)P_g(C_\alpha)
 =\frac{P_f(B)}{n!}\sum_\alpha\lambda_f(A_\alpha)P_g(C_\alpha)\\
 &=\frac{P_f(B)P_g(C)}{n!}\,\lambda_g(W^{(1)},\ldots,W^{(r)}).
\end{aligned}
\]
Finally $\det(G_f\boxt G_g)=\det(G_f)^{d_2}\det(G_g)^{d_1}=(P_f(B)P_g(C))^D$.
Taking determinants in \eqref{eq:Xi-factor},
\[
 \det H_{f\boxt g}(U)=\Big(\frac{P_f(B)P_g(C)}{n!}\Big)^D\lambda_g(W)^D
 =P_{f\boxt g}(U)^D
\]
for arbitrary $U$.  The maps $U^{(i)}\mapsto W^{(i)}$ are surjective, so
$P_{f\boxt g}\neq0$, and $f\boxt g$ is persistent by
Proposition~\ref{prop:certified}.
\end{proof}

For $n=3$ this is \cite[Corollary~27]{G26}; \cite[Theorem~30]{G26} gives the
two-sided version in every degree.  The earlier version of this note gave
Theorem~\ref{thm:factorized} under the additional hypothesis (a-multi), which
Lemma~\ref{lem:one-triangular} (or Theorem~\ref{thm:fixed-form}) makes
automatic.

With results of de Bondt, Theorem~\ref{thm:factorized} applies whenever one factor has dimension at
most six, or at most seven for cubics.

\begin{corollary}[One factor of dimension at most six]\label{cor:d-le-5}
Let $f\in\Sym^n\C^{d_1}$ and $g\in\Sym^n\C^{d_2}$ be persistent, $n\ge3$.  If
$\min(d_1,d_2)\le6$, or $\min(d_1,d_2)=7$ and $n=3$, then $f\boxt g$ is persistent.
\end{corollary}

\begin{proof}
By symmetry of the Kronecker product we may take $d_1=\min(d_1,d_2)$.  For $d_1=1$, $f=cx^n$ and
$\Nsp_f=0$.  For $2\le d_1\le5$, Theorem~\ref{thm:d-le-5} gives (T) at every admissible base; for
$d_1=6$, and for $d_1=7$ with $n=3$, Proposition~\ref{prop:d67} gives (T) at $(e_t,\ldots,e_t)$.
Apply Theorem~\ref{thm:factorized}.
\end{proof}

The case $d\le5$ rests on de Bondt's theorem on constant Hessian determinants \cite{dB15}, through
Theorem~\ref{thm:d-le-5}; the cases $d=6$ and $d=7$ rest on a second theorem of de Bondt, as follows.

\begin{proposition}[Six variables, and seven for cubics]\label{prop:d67}
Let $f\in\Sym^n\C^d$ be persistent with $d=6$, or with $d=7$ and $n=3$.  Then, in the
coordinates of the proof, $\Nsp_f(B)$ is simultaneously strictly triangularizable at
$B=(e_t,\ldots,e_t)$.  Consequently $f\boxt g$ is persistent for every persistent $g$ of the
same degree.
\end{proposition}

\begin{proof}
Let $k=d-2$, $r=n-2$.  By Proposition~\ref{prop:normal-form}, a shear of $s$ removing the affine part
of $g$, and a linear change of $X$ making the quadratic part $\tfrac12X^{T}X$,
\[
 f=t^{n-1}s+t^ng(X/t),\qquad g=\tfrac12X^{T}X+h,\qquad
 \nabla^2h=\textstyle\sum_{j=1}^rK_j,
\]
with $h$ of order at least three and $K_j$ homogeneous of degree $j$.  The $X$-block of $\nabla^2f$
is $t^rI+\sum_jt^{r-j}K_j(X)$, and the $s$-row of $H_f(A)$ is $((n-1)r!\prod_it(a_i),0,\ldots,0)$.

\emph{Nilpotence.}  For $X\in\C^k$ and $u\in\C^r$ take $a_i=e_t+u_iX$.  The fixed form is $t$, so
$\det H_f(A)=\det H_f(e_t,\ldots,e_t)$ by Theorem~\ref{thm:fixed-form}.  Expanding along the $s$-row
and $s$-column leaves the $X$-block of $H_f(A)$, which equals
$r!\big(I+\sum_j\binom rj^{-1}e_j(u)K_j(X)\big)$, since the polarization of $t^{r-j}K_j(X)$ at these
slots is $(r-j)!\,j!\,e_j(u)K_j(X)$.  Hence
$\det\big(I+\sum_j\binom rj^{-1}e_j(u)K_j(X)\big)=1$.  Choosing $u$ with $e_j(u)=\lambda\binom rj$
for all $j$ (the roots of $\prod_j(z+u_j)$ are arbitrary) gives $\det(I+\lambda\nabla^2h(X))=1$ for all
$\lambda$, so $\nabla^2h(X)$ is nilpotent for every $X$.

\emph{Triangularization.}  Here $k\le4$, or $k=5$ with $h$ a cubic form (if $n=3$, then $r=1$).
By de Bondt \cite[Theorem~5.8.6 (i), (ii)]{dB09}, $\nabla h$ is linearly triangularizable: there is
$S\in\mathrm{GL}_k(\C)$ with $S\,\nabla^2h(X)\,S^{-1}$ lower triangular, hence strictly so, for every
$X$.  Taking coefficients, $SK_j(X)S^{-1}$ is strictly lower
triangular for each $j$, and so are all multilinear polarizations of $K_j$.

\emph{Return to the polarized Hessian.}  $G=H_f(e_t,\ldots,e_t)$ pairs $t$ with $s$ with coefficient
$(n-1)r!$ and has $X$-block $r!I$, and no other entries.  So in the order $(t,X,s)$,
$G^{-1}H_f(A)$ is block lower triangular with diagonal blocks $\lambda_f(A)$,
$\lambda_f(A)I+\frac1{r!}\sum_j(\text{polarized }t^{r-j}K_j)$ and $\lambda_f(A)$.  Hence in the
ordered basis $(e_t,S^{-1}e_1,\ldots,S^{-1}e_k,e_s)$ every $N_f(A)=G^{-1}H_f(A)-\lambda_f(A)I$ is
strictly lower triangular.  The last sentence is Theorem~\ref{thm:factorized}.
\end{proof}

The nilpotence step uses no bound on $d$: for every persistent form, written as
in the proof with $d\ge2$, $\nabla^2h(X)$ is nilpotent for every $X$.

\begin{remark}[Earlier proofs in low dimension]\label{rem:small-d-history}
The cases $\min(d_1,d_2)\le3$ in every degree, and $\min(d_1,d_2)\le4$ for cubics, of
Corollary~\ref{cor:d-le-5} were obtained in the earlier version of this note from the classification
\cite[Theorem~5]{GO25}, by computing the normalized Hessian space of each normal form.  Those proofs
need neither Theorem~\ref{thm:fixed-form} nor de Bondt's theorems, and are given in
Appendix~\ref{app:small-d} (Corollaries~\ref{cor:small-d} and~\ref{cor:cubic-d4}).  When both
factors lie in the classified range these cases are \cite[Corollary~25]{G26}; for cubics with one factor
of dimension four they also follow from \cite[Corollary~27 and Proposition~32]{G26}.
\end{remark}

\section{Jordan closure}\label{sec:jordan}

Condition (T) is a normal-form condition.  The following criterion replaces
it by polynomial membership identities.

\begin{proposition}[Trace plus Jordan closure implies nilpotence]
\label{prop:TRJCNil}
Let $\Nsp\subseteq\End(V)$ be a linear space over a field of characteristic
zero.  Assume
\[
 \tr X=0\quad\text{for all }X\in\Nsp,
 \qquad
 XY+YX\in\Nsp\quad\text{for all }X,Y\in\Nsp.
\]
Then every $X\in\Nsp$ is nilpotent.
\end{proposition}

\begin{proof}
Jordan closure is equivalent to closure under squaring, since
\[
 XY+YX=(X+Y)^2-X^2-Y^2.
\]
Hence $X^k\in\Nsp$ for every $k\ge1$: from $X^k\in\Nsp$ we obtain
$2X^{k+1}=XX^k+X^kX\in\Nsp$.  Therefore
$\tr(X^k)=0$ for all $k\ge1$.  Newton's identities imply that all non-leading
coefficients of the characteristic polynomial of $X$ vanish, so
$\chi_X(t)=t^{\dim V}$.  Thus $X$ is nilpotent.
\end{proof}

The passage from pointwise nilpotence to simultaneous strict
triangularizability is false for arbitrary linear spaces of matrices.  Jordan
closure supplies the multiplicative closure needed for a classical theorem of
Jacobson.

\begin{theorem}[Trace--Jordan criterion]\label{thm:jacobson}
Let $\Nsp\subseteq\End(V)$ be a finite-dimensional linear space over $\C$.
If $\Nsp$ is trace zero and Jordan closed, then $\Nsp$ is simultaneously
strictly triangularizable.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:TRJCNil}, every element of $\Nsp$ is nilpotent.  Moreover
$\Nsp$ is a \emph{weakly closed} set in Jacobson's sense: for every
$X,Y\in\Nsp$,
\[
 XY+1\cdot YX\in\Nsp.
\]
Jacobson's generalized Engel theorem \cite{J52,J62} states that the associative
enveloping algebra $\mathcal A$ generated by a weakly closed set of nilpotent
linear transformations on a finite-dimensional vector space is nilpotent.
Thus $\mathcal A^m=0$ for some $m$.

For completeness, a nilpotent associative algebra of transformations is
simultaneously strictly triangularizable.  If $\mathcal A\neq0$, choose the
largest $k$ with $\mathcal A^kV\neq0$; then any nonzero
$v\in\mathcal A^kV$ satisfies $\mathcal A v=0$.  The induced algebra on
$V/\C v$ is again nilpotent.  Induction on $\dim V$ gives a complete invariant
flag on which every element of $\mathcal A$, hence every element of $\Nsp$,
acts strictly triangularly.
\end{proof}

\begin{corollary}\label{cor:TRJC-product}
Let $f$ and $g$ be persistent.  If, for some admissible base, $\Nsp_f$
satisfies (TR)+(JC), then $f\boxt g$ is persistent.
\end{corollary}

\begin{proof}
Combine Theorems~\ref{thm:jacobson} and~\ref{thm:factorized}.
\end{proof}

Neither hypothesis can be dropped from Theorem~\ref{thm:jacobson}, and (T)
does not imply (JC) for matrix spaces.  The strictly triangular space
$\Span\{E_{12},E_{23}\}$ is not Jordan closed, since
$E_{12}E_{23}+E_{23}E_{12}=E_{13}$.  Conversely, (JC) alone is not
sufficient, even for a family satisfying the certificate identity.  On
$\C^2$ let $H(u,v)=uv^{T}+vu^{T}$.  Then
$\det H(u,v)=-(u_1v_2-u_2v_1)^2=P(u,v)^2$ with $P(u,v)=i\det(u,v)$.  At the
base $(e_1,e_2)$, where $H=E_{12}+E_{21}$ and $P=i$, the normalized matrices
$H(e_1,e_2)^{-1}H(A)-\big(P(A)/P(e_1,e_2)\big)I$ at the four basis tuples
are $2E_{21}$, $0$, $2I$ and $2E_{12}$, so the normalized span is
$\langle I,E_{12},E_{21}\rangle$.  It is Jordan closed, since
$E_{12}E_{21}+E_{21}E_{12}=I$ and $E_{12}^2=E_{21}^2=0$, but it contains $I$,
of trace $2$.  This $H$ is not a polarized Hessian: $w^{T}H(u,v)w'$ is not
symmetric under exchanging $u$ and $w$, and its certificate is alternating,
which Theorem~\ref{thm:fixed-form} excludes for symmetric tensors.

\subsection*{A cubic algebra}
For cubics Jordan closure has a rigid interpretation.  Let $f\in\Sym^3V$ be
persistent, choose $b\in V$ with $H_f(b)$ nonsingular, and set
\[
 G=H_f(b),\qquad M(u)=G^{-1}H_f(u).
\]
Then $M(b)=I$.  Full symmetry of the cubic tensor implies
\begin{equation}\label{eq:comm-prod}
 M(u)v=M(v)u\qquad (u,v\in V).
\end{equation}
Indeed, pairing both sides with an arbitrary $w$ using the nondegenerate form
$G$ reduces \eqref{eq:comm-prod} to symmetry of the associated trilinear form.
Thus
\[
 u*v:=M(u)v
\]
defines a commutative bilinear product on $V$ with unit $b$.

\begin{proposition}\label{prop:cubic-assoc}
Assume the cubic normalized Hessian space is Jordan closed.  Then the product
$*$ above is associative.  Equivalently, $M(V)$ is a unital commutative
associative subalgebra of $\End(V)$ and $M(u)$ is left multiplication by $u$.
\end{proposition}

\begin{proof}
Since $M(b)=I$, $M(V)=\C I+\Nsp_f$, and Jordan closure of $\Nsp_f$ implies
Jordan closure of $M(V)$.  Since persistence implies conciseness by definition
\cite[Definition~1]{GO25}, the linear map
$M:V\to\End(V)$ is injective.  Hence for $u,v\in V$ there is a unique element
$q(u,v)$ with
\[
 M(q(u,v))=\frac12\big(M(u)M(v)+M(v)M(u)\big).
\]
Apply both sides to the unit $b$.  By \eqref{eq:comm-prod},
$q(u,v)=u*v$, so
\begin{equation}\label{eq:Jordan-L}
 M(u*v)=\frac12\big(M(u)M(v)+M(v)M(u)\big).
\end{equation}
Applying \eqref{eq:Jordan-L} to $w$ gives
\[
 2(u*v)*w=u*(v*w)+v*(u*w).
\]
Cyclically permuting $u,v,w$ yields three equations.  Subtracting any two shows
$(u*v)*w=u*(v*w)$ (over characteristic zero), hence associativity.
\end{proof}

\begin{proposition}\label{prop:jc-fails}
In the coordinates $(t,x,y,v,u,z)$ of $\C^6$ let
\[
 f=t^2z+t(xu+yv)+x^2v+y^3\in\Sym^3\C^6.
\]
Then $f$ is persistent, with $\det H_f(a)=-4a_t^6$.  At the admissible base
$b=e_t$, every $M(a)$ is lower triangular with all diagonal entries equal to
$a_t$, so $\Nsp_f(e_t)$ satisfies (T) and (TR).  But at no admissible base is
the normalized Hessian space of $f$ Jordan closed.
\end{proposition}

\begin{proof}
The determinant and the triangular form are direct computations; $\det G=-4$
at $b=e_t$.  For the product $*_b$ of $b=e_t$ one finds
\[
 e_x*e_x=2e_y,\qquad e_y*e_y=6e_v,\qquad e_x*e_y=0,
\]
so $(e_x*e_x)*e_y-e_x*(e_x*e_y)=12e_v\neq0$, and $*_b$ is not associative.

Suppose $\Nsp_f$ were Jordan closed at an admissible base $c$.  By
Proposition~\ref{prop:cubic-assoc}, $\mathcal A=M_c(V)$ is a unital commutative
associative subalgebra of $\End(V)$.  The element $M_c(b)=H_f(c)^{-1}H_f(b)$ of
$\mathcal A$ is invertible, and by the Cayley--Hamilton theorem its inverse is
a polynomial in it, hence lies in $\mathcal A$.  So
$M_b(u)=M_c(b)^{-1}M_c(u)\in\mathcal A$ for all $u$; both $M_b$ and $M_c$ are
injective by conciseness, so $M_b(V)=\mathcal A$ by dimension count.

Since $\mathcal A$ is closed under products, for $u,v\in V$ there is $w$ with
$M_b(u)M_b(v)=M_b(w)$.  By \eqref{eq:comm-prod} for the base $b$,
$M_b(p)b=M_b(b)p=p$ for all $p$, so evaluating at $b$ gives
$w=M_b(u)M_b(v)b=M_b(u)v=u*_bv$.  Hence $M_b(u*_bv)=M_b(u)M_b(v)$, which
makes $*_b$ associative, a contradiction.
\end{proof}

\begin{remark}\label{rem:G2-JC}
That persistence does not imply (TR)+(JC) at any admissible base already
follows from \cite{G26}: if the cubic of \cite[Proposition~35]{G26} had such a
base, Theorem~\ref{thm:jacobson} and \cite[Corollary~27]{G26} would make its
Kronecker square persistent; compare \cite[Remark~33]{G26}.
Proposition~\ref{prop:jc-fails} adds that Jordan closure can fail at every
admissible base even when (T) holds, in six variables.
\end{remark}

\section{The dimension of the normalized space}\label{sec:dimension}

For cubics $\dim\Nsp_f\le d-1$, since $\Nsp_f(b)$ is the image of the
hyperplane $\ker\ell$.  In higher degree the bound $\dim\Nsp_f\le d$ fails.
We first note that the dimension does not depend on the base.  Extend $P_f$
and $H_f$ linearly to $V^{\otimes r}$.

\begin{lemma}\label{lem:base-independent}
For every admissible base $B$,
$\Nsp_f(B)=G_B^{-1}H_f(\ker P_f)$, where $G_B=H_f(B)$.  In particular
$\dim\Nsp_f(B)=\dim H_f(\ker P_f)$ does not depend on $B$.
\end{lemma}

\begin{proof}
Decomposable tensors span $V^{\otimes r}$, so $\Nsp_f(B)$ is the image of the
linear extension $N(\tau)=G_B^{-1}H_f(\tau)-\frac{P_f(\tau)}{P_f(B)}I$.  Put
$\beta=b_1\otimes\cdots\otimes b_r$; then $G_B^{-1}H_f(\beta)=I$, so
$N(\tau)=G_B^{-1}H_f\big(\tau-\tfrac{P_f(\tau)}{P_f(B)}\beta\big)$, and
$\tau-\frac{P_f(\tau)}{P_f(B)}\beta\in\ker P_f$.  Conversely
$N(\tau)=G_B^{-1}H_f(\tau)$ for $\tau\in\ker P_f$.
\end{proof}

\begin{proposition}\label{prop:dim-example}
In the coordinates $(t,x,y,u,v,z)$ of $\C^6$ let
\[
 f=t^3z+t^2(xu+yv)+x^2y^2\in\Sym^4\C^6.
\]
Then $\det H_f(a,b)=-576\,a_t^6b_t^6$, so $f$ is persistent, and
$\dim\Nsp_f(B)=8>6$ at every admissible base $B$.
\end{proposition}

\begin{proof}
The determinant is a direct computation; at $B=(e_t,e_t)$, $\det G=-576$ and
every $M_f(a,b)$ is lower triangular with diagonal $a_tb_t$.  Here
$P_f(a,b)$ is a multiple of $a_tb_t$, so $\ker P_f$ is spanned by the
$e_i\otimes e_j$ with $(i,j)\neq(t,t)$, and $H_f(e_i,e_j)$ is the Hessian
matrix of the quadric $\partial_i\partial_jf$.  For $(i,j)\neq(t,t)$ these
quadrics are multiples of $t^2$ (for $(t,z)$, $(x,u)$, $(y,v)$), the products
$2tu$, $2tx$, $2tv$, $2ty$ (for $(t,x)$, $(t,u)$, $(t,y)$, $(t,v)$), the
quadrics $2y^2$, $4xy$, $2x^2$ coming from $x^2y^2$ (for $(x,x)$, $(x,y)$,
$(y,y)$), and zero otherwise.  Their Hessian matrices span a space of
dimension $1+4+3=8$, as an exact rank computation confirms.  By
Lemma~\ref{lem:base-independent}, $\dim\Nsp_f(B)=8$ at every admissible base.
\end{proof}

The same construction in more variables gives quadratic growth.  For
$d=2m+2$ and coordinates $(t,X,U,z)$ with $X,U\in\C^m$ let
\[
 f_m=t^3z+t^2X^{T}U+(X^{T}X)^2.
\]

\begin{proposition}\label{prop:family}
For every $m\ge1$, $\det H_{f_m}(a,b)=(-1)^{m+1}\,36\cdot4^m\,(a_tb_t)^{2m+2}$,
so $f_m$ is persistent, and $\dim\Nsp_{f_m}(B)=2m+1+m(m+1)/2$ at every
admissible base $B$.
\end{proposition}

\begin{proof}
Since $\partial_zf_m=t^3$ and $\partial_{U_k}f_m=t^2X_k$, the $z$-row of
$H_{f_m}(a,b)$ is nonzero only in the $t$-column, the $U$-rows only in the
$t$- and $X$-columns, and the $X$-rows vanish in the $z$-column.  With rows
ordered $(z,U,X,t)$ and columns $(t,X,U,z)$ the matrix is therefore block
lower triangular, with diagonal blocks $6a_tb_t$, $2a_tb_tI_m$, $2a_tb_tI_m$
and $6a_tb_t$.  The row permutation has $m^2+4m+1$ inversions, which gives
the determinant.  So $f_m$ is persistent by
Proposition~\ref{prop:certified}, with certificate a multiple of $a_tb_t$,
and $\ker P_{f_m}$ is spanned by the $e_i\otimes e_j$ with
$(i,j)\neq(t,t)$.

By Lemma~\ref{lem:base-independent}, and since a quadric is determined by its
Hessian matrix, $\dim\Nsp_{f_m}(B)$ is the dimension of the span of the
quadrics $\partial_i\partial_jf_m$ with $(i,j)\neq(t,t)$.  These are $3t^2$
for $(t,z)$; $t^2$ for $(X_k,U_k)$; $2tU_k$ for $(t,X_k)$; $2tX_k$ for
$(t,U_k)$;
\[
 8X_kX_l+4\delta_{kl}\,X^{T}X\qquad\text{for }(X_k,X_l);
\]
and zero for every other pair.  For a symmetric matrix $A$,
$\sum_{k,l}A_{kl}\big(8X_kX_l+4\delta_{kl}X^{T}X\big)=4X^{T}\big(2A+\tr(A)I\big)X$,
and $A\mapsto2A+\tr(A)I$ is invertible on symmetric matrices, with
eigenvalue $2$ on trace-free matrices and $m+2$ on scalars.  So the last
group spans all $m(m+1)/2$ quadrics in $X$.  The four groups have disjoint
monomial supports, and the dimension is $1+m+m+m(m+1)/2$.
\end{proof}

For $m=1,2,3,4$ this gives $4,8,13,19$, in agreement with exact computation
of the normalized spaces at $(e_t,e_t)$.

In at most five variables the dimension is bounded, and five variables
already suffice for it to exceed $d$.

\begin{proposition}[Dimension of the normalized space for $d\le5$]\label{prop:dim-small}
Let $f\in\Sym^n\C^d$ be persistent, $n\ge3$.  Then $\dim\Nsp_f(B)\ge d-1$.  If $d\le5$, then
$\dim\Nsp_f(B)\le\lfloor d^2/4\rfloor$; hence $\dim\Nsp_f(B)\in\{d-1,d\}$ for $d\le4$.  The quartic
\[
 f=t^3s+t^2\big(xz+\tfrac12y^2\big)+x^3y\in\Sym^4\C^5
\]
is persistent with $\det H_f(a,b)=288\,(a_tb_t)^5$ and $\dim\Nsp_f(B)=6$ at every admissible base.
So $d=5$ is the smallest dimension with $\dim\Nsp_f>d$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:base-independent} we may take $B=(b,\ldots,b)$ with $t(b)=1$.  For $v\in\ker t$ the
tuple $A_v=(v,b,\ldots,b)$ has $\lambda_f(A_v)=0$, and full symmetry gives
$H_f(A_v)b=H_f(B)v$, so $N_f(A_v)b=v$.  Thus $v\mapsto N_f(A_v)$ is injective on $\ker t$, and
$\dim\Nsp_f\ge d-1$.

For $d=1$ the space is zero.  For $2\le d\le5$ take the coordinates of Theorem~\ref{thm:d-le-5}
with the shears of Remark~\ref{rem:d-le-5-range}, so that $g$ has no affine part and its quadratic
part has antidiagonal Hessian, and take $b=e_t$.  Then $G=H_f(B)$ is antidiagonal and invertible,
and each generator $N_f(A)$ is strictly lower triangular with $GN_f(A)=H_f(A)-\lambda_f(A)G$
symmetric; these two linear conditions pass to the span $\Nsp_f(B)$.  Reflection across the
antidiagonal pairs the strictly lower triangular positions, up to nonzero scalars fixed by $G$; the
$\lfloor d/2\rfloor$ positions on the antidiagonal are fixed.  So $\Nsp_f(B)$ lies in a space of
dimension $\big(\binom d2+\lfloor d/2\rfloor\big)/2=\lfloor d^2/4\rfloor$.

For the example, the polarized Hessian is antidiagonal-triangular as in Theorem~\ref{thm:d-le-5}
with antidiagonal $(6,2,2,2,6)\,a_tb_t$, giving $288\,(a_tb_t)^5$.  The certificate is a multiple of
$a_tb_t$, so $\ker P_f$ is spanned by the $e_i\otimes e_j$ with $(i,j)\neq(t,t)$, and $H_f(e_i,e_j)$ is
the Hessian matrix of the quadric $\partial_i\partial_jf$.  By Lemma~\ref{lem:base-independent},
$\dim\Nsp_f$ is therefore the dimension of the span of these Hessian matrices, equivalently of the
quadrics $\partial_i\partial_jf$, $(i,j)\neq(t,t)$.  These are $3t^2$ $(t,s)$, $t^2$ $(x,z)$ and
$(y,y)$, $2tz$ $(t,x)$, $2ty$ $(t,y)$, $2tx$ $(t,z)$, $6xy$ $(x,x)$, $3x^2$ $(x,y)$ and zero
otherwise, spanning $\langle t^2,tx,ty,tz,xy,x^2\rangle$ of dimension six.
\end{proof}

For cubics $\dim\Nsp_f=d-1$ by the bound at the start of this section, so the
example is also of smallest degree.  The proposition proves the observation
\eqref{eq:dim-observation} of Section~\ref{sec:computations} for every
persistent form with $d\le4$.

\begin{remark}[Isobaric forms]\label{rem:isobaric}
Call $f\in\Sym^n\C^d$ isobaric of weight $d-1$ if every monomial $x^\alpha$ in it has
$\sum_jj\alpha_j=d-1$ \cite[Definition~14]{GO25}.  Its Hessian matrix vanishes below the antidiagonal,
with antidiagonal entries multiples of $x_0^{n-2}$, so by the argument of Theorem~\ref{thm:d-le-5} it is
persistent whenever $\Hess f\neq0$.  For a persistent such form the certificate is a multiple of
$\prod_ix_0(a_i)$, so by Lemma~\ref{lem:base-independent} $\dim\Nsp_f$ equals the dimension of the
span of the $H_f(e_I)$ with $I\neq(0,\ldots,0)$ (at $B=(e_0,\ldots,e_0)$, $\Nsp_f(B)$ is spanned by the
$G^{-1}H_f(e_I)$), and $H_f(e_I)$ is supported on the entries $(a,b)$ with
$a+b=d-1-\mathrm{wt}(I)$.  For each weight $w\ge1$ the contribution is at most the smaller of the
number of multisets $I$ of weight $w$ (one for $w=1$) and the number of symmetric positions with
$a+b=d-1-w$; summing gives $\dim\Nsp_f\le1+1+1=3$ for $d=4$ and $\le1+2+1+1=5$ for $d=5$, in every
degree.  Since $\dim\Nsp_f$ is a $\mathrm{GL}$-invariant, the persistent
forms $t^3s+t^2xy+x^4$ ($\dim\Nsp=4$) and the quartic of Proposition~\ref{prop:dim-small}
($\dim\Nsp=6$) are not equivalent to isobaric forms of weight $d-1$.  More generally, for every
$n\ge4$ the form $t^{n-1}s+t^{n-2}xy+x^n$ is persistent by Theorem~\ref{thm:d-le-5} (here $g=xy+x^n$),
and with $r=n-2$ the quadrics $\partial_If$ for $I=t^{r-1}s,\ t^{r-1}x,\ t^{r-1}y,\ x^r$ are nonzero
multiples of $t^2$, $ty$, $tx$, $x^2$, while every other multiset $I\neq t^r$ gives a multiple of $t^2$
or zero; so $\dim\Nsp_f=4$.  Theorem~5 of \cite{GO25} covers $d=4$ only for
$n=3$; the remark shows that the isobaric construction \cite[Proposition~33]{GO25} does not exhaust
persistent forms with $d=4$ once $n\ge4$.
\end{remark}

\subsection*{A sharp bound under (T)}
Every element of $\Nsp_f(B)$ is self-adjoint for the nondegenerate symmetric form $G_f=H_f(B)$,
since $G_fN_f(A)=H_f(A)-\lambda_f(A)G_f$ is symmetric.  Under (T) this gives a normal form for the
pair.

\begin{lemma}[Isotropic flags]\label{lem:isotropic-flag}
Let $G$ be a nondegenerate symmetric bilinear form on $V=\C^d$, and let $\Nsp\subseteq\End(V)$ be a
set of $G$-self-adjoint endomorphisms that is simultaneously strictly triangularizable.  Then $V$ has
a basis $e_1,\ldots,e_d$ in which $G$ is antidiagonal, that is $G(e_i,e_j)=0$ unless $i+j=d+1$,
and every element of $\Nsp$ is strictly lower triangular, that is
$Ne_j\in\Span\{e_{j+1},\ldots,e_d\}$ for all $j$.
\end{lemma}

\begin{proof}
We induct on $d$.  For $d\le1$ every element of $\Nsp$ is zero and any basis works.  Let $d\ge2$.
The associative algebra generated by $\Nsp$ is nilpotent, hence so are the algebras it induces on
invariant subspaces and on their quotients; so, as in the proof of Theorem~\ref{thm:jacobson}, the
induced families are again simultaneously strictly triangularizable, and on a nonzero space they
have a nonzero common kernel vector.  For a subspace $U$ write $U^\perp$ for its orthogonal with
respect to $G$.  If $U$ is invariant under $\Nsp$, so is $U^\perp$, since $G(Nw,u)=G(w,Nu)=0$ for
$w\in U^\perp$ and $u\in U$.

\emph{An isotropic common kernel vector.}  Let $K$ be the common kernel of $\Nsp$; it is nonzero.
If $\dim K\ge2$, the quadratic form $G(v,v)$ has a nonzero zero on any two-dimensional subspace of
$K$, since $\C$ is algebraically closed.  If $K=\C v$ with $G(v,v)\neq0$, then $V=K\oplus K^\perp$,
and $K^\perp$ is invariant and nonzero, so it contains a nonzero common kernel vector, which lies in
$K\cap K^\perp=0$, a contradiction.  So $K$ contains a nonzero $e_d$ with $G(e_d,e_d)=0$.  Put
$L=\C e_d$; then $L\subseteq L^\perp$.

\emph{The image lies in $L^\perp$.}  For every $N\in\Nsp$ and $v\in V$,
$G(Nv,e_d)=G(v,Ne_d)=0$.  So $N(V)\subseteq L^\perp$; in particular $L^\perp$ and $L$ are invariant.

\emph{A hyperbolic pair.}  Choose $e_1$ with $G(e_1,e_d)=1$ and replace it by
$e_1-\tfrac12G(e_1,e_1)e_d$, so that $G(e_1,e_1)=0$.  The plane $\Pi=\Span\{e_1,e_d\}$ is
nondegenerate, so $V=\Pi\oplus\Pi^\perp$.  Moreover $\Pi^\perp\subseteq L^\perp$ and
$\Pi^\perp\cap L=0$, so $L^\perp=\Pi^\perp\oplus L$, and the projection $L^\perp\to L^\perp/L$
restricts to an isomorphism from $\Pi^\perp$ onto $L^\perp/L$ that carries $G$ to the induced form
$\bar G(\bar v,\bar w)=G(v,w)$.  This form is well defined because $L$ is orthogonal to $L^\perp$,
and it is nondegenerate because $G$ is nondegenerate on $\Pi^\perp$.

\emph{Induction.}  The maps $\bar N$ induced on $L^\perp/L$ are $\bar G$-self-adjoint, since
$\bar G(\bar N\bar v,\bar w)=G(Nv,w)=G(v,Nw)$, and simultaneously strictly triangularizable.  By
induction $L^\perp/L$ has a basis $\bar e_2,\ldots,\bar e_{d-1}$ in which $\bar G$ is antidiagonal
and every $\bar N$ is strictly lower triangular.  Let $e_j\in\Pi^\perp$ be the lift of $\bar e_j$.
In the basis $e_1,\ldots,e_d$ the form $G$ is antidiagonal: $G(e_1,e_d)=1$,
$G(e_1,e_1)=G(e_d,e_d)=0$, the middle vectors are orthogonal to $e_1$ and $e_d$, and
$G(e_i,e_j)=\bar G(\bar e_i,\bar e_j)$ for $2\le i,j\le d-1$.  Every $N\in\Nsp$ is strictly lower
triangular: $Ne_d=0$; for $2\le j\le d-1$, $Ne_j$ lies in $L^\perp=\Span\{e_2,\ldots,e_d\}$ and its
image $\bar N\bar e_j$ in $L^\perp/L$ lies in $\Span\{\bar e_{j+1},\ldots,\bar e_{d-1}\}$, so
$Ne_j\in\Span\{e_{j+1},\ldots,e_d\}$; and $Ne_1\in L^\perp=\Span\{e_2,\ldots,e_d\}$ because the
image of $N$ lies in $L^\perp$.
\end{proof}

\begin{theorem}[Sharp bound under (T)]\label{thm:dim-bound}
Let $f\in\Sym^n\C^d$ be persistent, $n\ge3$.  If $\Nsp_f(B)$ satisfies (T) at some admissible base
$B$, then $\dim\Nsp_f(B')\le\lfloor d^2/4\rfloor$ at every admissible base $B'$.  In particular this
holds for every persistent $f$ with $d\le6$.
\end{theorem}

\begin{proof}
Let $G=H_f(B)$.  Every element of $\Nsp_f(B)$ is $G$-self-adjoint, so by
Lemma~\ref{lem:isotropic-flag} there is a basis in which $G$ is antidiagonal, with nonzero
antidiagonal entries $g_i=G(e_i,e_{d+1-i})$, and $\Nsp_f(B)$ lies in the space $\mathcal S$ of strictly
lower triangular matrices $N$ with $GN$ symmetric.  Since $(GN)_{ij}=g_iN_{d+1-i,j}$, the map
$N\mapsto GN$ is a linear isomorphism from $\mathcal S$ onto the symmetric matrices supported on the
positions $(i,j)$ with $i+j\le d$, strictly above the antidiagonal; the inverse is $\Sigma\mapsto
G^{-1}\Sigma$, and $G^{-1}\Sigma$ is strictly lower triangular for such $\Sigma$.  There are
$\binom d2$ such positions, $\lfloor d/2\rfloor$ of them on the diagonal, so
\[
 \dim\mathcal S=\tfrac12\Big(\tbinom d2+\lfloor d/2\rfloor\Big)=\lfloor d^2/4\rfloor .
\]
Hence $\dim\Nsp_f(B)\le\lfloor d^2/4\rfloor$, and by Lemma~\ref{lem:base-independent} the same holds
at every admissible base.  For $2\le d\le5$, (T) holds by Theorem~\ref{thm:d-le-5}, and for $d=6$ by
Proposition~\ref{prop:d67}; for $d=1$, $\Nsp_f=0$.
\end{proof}

For $d\le5$ this is the bound of Proposition~\ref{prop:dim-small}, where Theorem~\ref{thm:d-le-5}
supplies the basis of Lemma~\ref{lem:isotropic-flag} directly.  For cubics the bound $d-1$ at the
start of this section is stronger.  The bound is attained by quartics in every dimension.  Write
$d=2r+2+\epsilon$ with $\epsilon\in\{0,1\}$, and order the coordinates as
\[
 t,\ x_1,\ldots,x_r,\ [z],\ y_r,\ldots,y_1,\ s,
\]
where $z$ is present only for odd $d$.  For $1\le j\le r$ put $P_j=x_j\sum_{i\le j}x_i^2$, and write
$y_{r+1}$ for $x_r$ if $d$ is even and $r\ge1$, and for $z$ if $d$ is odd.  Let
\[
 f_d=t^3s+t^2\Big(\sum_{i=1}^rx_iy_i+\frac\epsilon2z^2\Big)+\sum_{j=1}^ry_{j+1}P_j
 \in\Sym^4\C^d .
\]
For example $f_4=t^3s+t^2x_1y_1+x_1^4$, $f_5=t^3s+t^2(x_1y_1+\tfrac12z^2)+x_1^3z$ and
$f_6=t^3s+t^2(x_1y_1+x_2y_2)+x_1^3y_2+x_2^2(x_1^2+x_2^2)$.

\begin{proposition}[Quartics attaining the bound]\label{prop:dim-sharp}
For every $d\ge2$, $\nabla^2f_d$ vanishes below the antidiagonal and its antidiagonal is
$t^2(3,1,\ldots,1,3)$.  Hence
$\det H_{f_d}(a,b)=(-1)^{d(d-1)/2}\,9\cdot2^d\,(a_tb_t)^d$, $f_d$ is persistent, (T) holds at every
admissible base, and $\dim\Nsp_{f_d}(B)=\lfloor d^2/4\rfloor$ at every admissible base $B$.
\end{proposition}

\begin{proof}
\emph{Shape.}  Number the coordinates $1,\ldots,d$ in the stated order, so that $t,x_i,z,y_i,s$ have
positions $1$, $i+1$, $r+2$, $d-i$, $d$.  An entry lies on or above the antidiagonal when the two
positions add to at most $d+1$.  The second partials of $t^3s$ and of
$t^2(\sum_ix_iy_i+\tfrac\epsilon2z^2)$ lie on or above the antidiagonal, and the entries on it are
$3t^2$ for $(t,s)$, $t^2$ for $(x_i,y_i)$ and $t^2$ for $(z,z)$.  The summand $y_{j+1}P_j$ involves
only $x_1,\ldots,x_j$ and $y_{j+1}$, and is linear in $y_{j+1}$ unless $y_{j+1}=x_r$, so its
nonzero second partials sit at pairs of these $x$'s and at pairs $(x_i,y_{j+1})$.  Two of these
$x$'s have positions adding to at most $2r+2\le d$, and $x_i$ with $i\le j$ and $y_{j+1}$ have
positions adding to $d+i-j\le d$ if $j<r$, and to $i+r+3\le d$ if $y_{r+1}=z$.  So the quartic part
contributes only strictly above the antidiagonal.  As in the proof of Theorem~\ref{thm:d-le-5},
polarization sends $0$ to $0$ and $ct^2$ to $2c\,a_tb_t$, so $H_{f_d}(a,b)$ vanishes below the
antidiagonal with antidiagonal $2a_tb_t(3,1,\ldots,1,3)$.  This gives the determinant, persistence
by Proposition~\ref{prop:certified}, with certificate a multiple of $a_tb_t$, and, by the last
paragraph of the proof of Theorem~\ref{thm:d-le-5}, that every element of $\Nsp_{f_d}(B)$ is strictly
lower triangular at every admissible base $B$.

\emph{Dimension.}  By Theorem~\ref{thm:dim-bound} it suffices to exhibit $\lfloor d^2/4\rfloor$
linearly independent elements.  As in the proof of Proposition~\ref{prop:dim-example},
Lemma~\ref{lem:base-independent} identifies $\Nsp_{f_d}(B)$ with the span of the quadrics
$\partial_u\partial_vf_d$, $\{u,v\}\neq\{t,t\}$.  Let $Q=\sum_jy_{j+1}P_j$.  The partials involving
$t$ give the $d-1$ monomials $t^2$, $tx_i$, $ty_i$ and, for odd $d$, $tz$.  Every other partial is
$t^2$ or zero plus a second partial of $Q$, which is free of $t$.  We show that the span of the
second partials of $Q$ contains every quadric in $x_1,\ldots,x_r$ and every $x_iy_{j+1}$ with
$1\le i\le j\le b$, where $b=r-1+\epsilon$.

\emph{Quadrics in $x$.}  If $y_{j+1}$ is not $x_r$, it occurs in $Q$ only in $y_{j+1}P_j$, and
$\partial_{x_i}\partial_{y_{j+1}}Q=\partial_{x_i}P_j$ is $2x_ix_j$ for $i<j$ and
$3x_j^2+\sum_{i<j}x_i^2$ for $i=j$.  If $d$ is even and $r\ge1$, $x_r$ occurs in $Q$ only in
$x_rP_r=x_r^4+x_r^2\sum_{i<r}x_i^2$, and $\partial_{x_i}\partial_{x_r}Q$ is $4x_ix_r$ for $i<r$ and
$12x_r^2+2\sum_{i<r}x_i^2$ for $i=r$.  By induction on $j$ these give every $x_ix_j$ with
$i\le j\le r$.

\emph{Mixed terms.}  Modulo quadrics in $x$, for $1\le i<j\le b$ one has
$\partial_{x_i}\partial_{x_j}Q\equiv2x_iy_{j+1}$, and for $1\le j\le b$
\[
 \partial_{x_j}^2Q\equiv6x_jy_{j+1}+2\sum_{l=j+1}^{b}x_ly_{l+1},
\]
since $\partial_{x_j}^2P_l$ is $6x_j$ for $l=j$, $2x_l$ for $l>j$ and $0$ for $l<j$, and for even $d$
the summand with $l=r$ is $2x_r^2$.  Descending induction on $j$ gives every $x_iy_{j+1}$ with
$i\le j\le b$.

The three groups consist of distinct monomials, so they are linearly independent, and they number
\[
 (d-1)+\frac{r(r+1)}2+\frac{b(b+1)}2=\Big\lfloor\frac{d^2}4\Big\rfloor,
\]
with empty groups counted as zero: for $d=2r+2$ the sum is $(r+1)^2$, and for $d=2r+3$ it is
$(r+1)(r+2)$.
\end{proof}

The quartic $f_5$ is the quartic of Proposition~\ref{prop:dim-small}, with $x_1,z,y_1$ renamed
$x,y,z$, and $f_4$ is the form $t^3s+t^2xy+x^4$ of Remark~\ref{rem:isobaric}.  The quartic $f_6$ has
$\dim\Nsp=9$, one more than the quartic of Proposition~\ref{prop:dim-example}, and the family of
Proposition~\ref{prop:family} grows like $d^2/8$, half the rate of the bound.  For $d\ge7$ and $n\ge4$
we do not know whether every persistent form satisfies the bound; by Theorem~\ref{thm:dim-bound} it
would follow from (T) at some admissible base.

\section{Computations}\label{sec:computations}

Every finite identity stated in Sections~\ref{sec:counterexample},
\ref{sec:homaloidal}, \ref{sec:jordan} and~\ref{sec:dimension} was checked by
exact symbolic computation over $\mathbb Q$, with symbolic slots or the specified
specializations; no floating-point arithmetic was used.  The
determinants of Example~\ref{ex:keller} were computed as identities of integer
polynomials.  The general statements of Propositions~\ref{prop:padding}
and~\ref{prop:family} were checked in the same way for $d\in\{6,7,8\}$ with
$4\le n\le9$, and for $m\le5$, and Proposition~\ref{prop:normal-form} on eleven
instances including coordinate changes of examples from this note and
\cite[Theorem~5 and Example~28]{GO25}.  Two of these eleven instances are the
quartic of Proposition~\ref{prop:dim-example}, in the coordinates given there
and after a random integer change of coordinates with entries in
$\{-2,\dots,2\}$.  For these two the certificate was not expanded with
symbolic slots: $\det H_f(a,b)$ was evaluated at three random pairs of integer
vectors with entries in $\{-3,\dots,3\}$ for each instance, skipping pairs with
$\ell(a)\ell(b)=0$ (one of the six), and $\det H_f(a,b)/(\ell(a)\ell(b))^6$ took
one nonzero value at the remaining pairs of each instance.

The results added to Sections~\ref{sec:homaloidal}, \ref{sec:kronecker}
and~\ref{sec:dimension} in this version were checked in the same way.  For the
quartic of Proposition~\ref{prop:dim-small} the determinant was expanded with
symbolic slots, and the dimension of the normalized space was computed at two
admissible bases.  Random forms of Remark~\ref{rem:d-le-5-range}, for $d=4$
with $3\le n\le7$ and for $d=5$ with $3\le n\le6$, after a random integer
change of coordinates, passed the fixed-form test (on random integer tuples
for every instance and also with symbolic slots for the first of the four
instances at $d=4$, $n=4$), the test of condition (T) at a
random admissible base, and the dimension test $d-1\le\dim\Nsp_f\le\lfloor d^2/4\rfloor$.  For
$(d,n)\in\{(6,3),(6,4),(6,5),(7,3)\}$, the examples of
Propositions~\ref{prop:jc-fails} and~\ref{prop:dim-example}, the form $f_2$ of
Proposition~\ref{prop:family}, and random persistent forms with antitriangular
Hessian after a random linear change of $X$ passed the tests
$\det(I+\lambda Q^{-1}\nabla^2h)=1$ and (T) at $(e_t,\ldots,e_t)$.
Here $Q=\nabla^2g(0)$ and $h$ is the part of $g$ of degree at least three,
before normalizing the quadratic part.  A Gr\"obner basis computation confirms that
$\nabla g$ is a polynomial automorphism for seven instances, among them the
non-persistent forms of Theorem~\ref{thm:counterexample} and
Proposition~\ref{prop:padding}.

For the quartics $f_d$ of Proposition~\ref{prop:dim-sharp} with $2\le d\le18$ the following were
checked in exact rational arithmetic: the shape of $\nabla^2f_d$ and of its antidiagonal; the
vanishing below the antidiagonal of every polarized Hessian, read from the fourth derivative tensor
(and, for $d\le7$, the determinant expanded with symbolic slots); strict lower triangularity of every
normalized matrix $N_{f_d}(e_i,e_j)$, computed from the definition at $(e_t,e_t)$ and at a random
integer admissible base; and $\dim\Nsp_{f_d}=\lfloor d^2/4\rfloor$ at both bases, by rank over
$\mathbb Q$ and without using Lemma~\ref{lem:base-independent}.  The construction in the proof of
Lemma~\ref{lem:isotropic-flag} was also run as an algorithm modulo a large prime, on $66$ random
families of self-adjoint strictly lower triangular matrices disguised by a random change of basis and
on the normalized spaces of $f_d$ for $d\le10$ at a random base in random coordinates; every output
basis had an antidiagonal Gram matrix and a strictly lower triangular family, and a nonisotropic
common kernel line never occurred.

The earlier version of this note surveyed Jordan closure exactly on $320$
distinct certified inputs: ten named normal forms, all $156$ certified sums of
at most three distinct coefficient-one quartic monomials in four variables,
$151$ quintics in four variables from a partial search, and four Kronecker
products computed in the full product space, of dimensions $4,6,8,9$.  One named quartic also occurs in the quartic
search and is counted once in the total.  All
$2204$ Jordan-pair membership tests passed, six nonpersistent controls failed
(JC), and
\begin{equation}\label{eq:dim-observation}
 \dim\Nsp_f\in\{d-1,d\}
\end{equation}
for every persistent input.  Apart from the products, all inputs had $d\le4$,
and there was no reduction by $\mathrm{GL}$-orbits.
Propositions~\ref{prop:jc-fails} and~\ref{prop:dim-example} show that both
regularities fail in six variables, so the surveyed range is not
representative.  The scripts and outputs of this survey are in the software
record cited before the references, which accompanies the earlier version; it does
not contain the checks of the present version described above.

\section{Questions}

\begin{question}\label{q:smallest}
For which $(n,d)$ does condition (a) of \cite[Theorem~2]{GO25} imply
persistence?  It does for $n=3$ \cite[Corollary~4]{GO25} and for $d=2,3$
(Proposition~\ref{prop:d-le-3}), and it does not for $n\ge4$ and $d\ge6$
(Theorem~\ref{thm:counterexample} and Proposition~\ref{prop:padding}).  What
happens for $d=4$ and $d=5$ when $n\ge4$?  By Theorem~\ref{thm:d-le-5}, for
these $d$ the question is whether (a) forces homaloidality
(Remark~\ref{rem:d-le-5-range}).
\end{question}

\begin{question}\label{q:kron-char}
Which persistent $f$ have $f\boxt g$ persistent for every persistent $g$?
Condition (T) at some admissible base suffices
(Theorem~\ref{thm:factorized}); the cubic of \cite[Proposition~35]{G26} shows
that persistence alone does not.
\end{question}

\appendix

\section{Earlier proofs for factors of dimension at most four}\label{app:small-d}

These two special cases of Corollary~\ref{cor:d-le-5} use only the normal forms of
\cite[Theorem~5]{GO25} and Theorem~\ref{thm:factorized}.

\begin{corollary}[One factor of dimension at most three]\label{cor:small-d}
Let $f\in\Sym^n\C^{d_1}$ and $g\in\Sym^n\C^{d_2}$ be persistent.  If
$\min(d_1,d_2)\le3$, then $f\boxt g$ is persistent.
\end{corollary}

\begin{proof}
For $d=2$ and $d=3$, \cite[Theorem~5]{GO25} gives, up to $\mathrm{GL}$,
respectively the normal forms
\[
 x_0^{n-1}x_1,
 \qquad
 x_0^{n-1}x_2+x_0^{n-2}x_1^2.
\]
At the diagonal base $(e_0,\ldots,e_0)$, a direct calculation gives
\[
 \Nsp_{x_0^{n-1}x_1}=\C E_{21}
\]
and, for the ternary normal form,
\[
 \Nsp\subseteq
 \Span\{E_{21}+c_nE_{32},\ E_{31}\}
\]
for a nonzero scalar $c_n$.  Both spaces are strictly lower triangular.
Thus the low-dimensional factor satisfies the hypothesis of
Theorem~\ref{thm:factorized}; symmetry of the Kronecker product in its two
factors finishes the proof.
\end{proof}

\begin{corollary}[Cubics with one factor of dimension at most four]
\label{cor:cubic-d4}
Let $f\in\Sym^3\C^{d_1}$ and $g\in\Sym^3\C^{d_2}$ be persistent.  If
$\min(d_1,d_2)\le4$, then $f\boxt g$ is persistent.
\end{corollary}

\begin{proof}
The cases $d\le3$ follow from Corollary~\ref{cor:small-d}.  For $d=4$,
\cite[Theorem~5]{GO25} puts a persistent cubic, up to $\mathrm{GL}$, in the form
\[
 f=a x_0^2x_3+b x_0x_1x_2+c x_1^3,\qquad ab\neq0.
\]
Its Hessian at $e_0$ is nonsingular, and with
$M(v)=H_f(e_0)^{-1}H_f(v)$ one computes
\[
 M(v)-v_0I=
 \begin{pmatrix}
 0&0&0&0\\
 v_1&0&0&0\\
 v_2&\frac{6c}{b}v_1&0&0\\
 v_3&\frac{b}{2a}v_2&\frac{b}{2a}v_1&0
 \end{pmatrix}.
\]
Hence the normalized Hessian space is simultaneously strictly lower triangular.
Apply Theorem~\ref{thm:factorized}.
\end{proof}

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. This note
originated in a reading of Gharahi's preprint \cite{G26v1}. The proofs, text and verification code were
primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating
adversarially: results were reviewed in multi-model audits, each system checking work produced by the
other. The author designed and directed the research program. \par
The decision to circulate this document is the author's; the mathematics itself awaits external
verification. Accordingly, the results are offered as \emph{proof candidates pending external review},
and no claim in this document should be treated as established until that review has occurred.

\section*{Acknowledgments}
The starting point for this note is Masoud Gharahi's work on Kronecker
products \cite{G26} and the Hessian characterization developed with Giorgio
Ottaviani in \cite{GO25}.  I am grateful for the clarity of those
formulations, which make both the counterexample and the fixed form visible.
This is a preliminary note; comments and corrections are welcome.

\medskip\noindent{\small Preprint DOI (all versions): \PaperDOI. Software DOI (computations of the earlier version): \SoftwareDOI. Version 4 adds Proposition~\ref{prop:d-le-3}.\par}


\begin{thebibliography}{99}

\bibitem{BCW82}
H.~Bass, E.~H.~Connell and D.~Wright,
\emph{The Jacobian conjecture: reduction of degree and formal expansion of the
inverse},
Bull. Amer. Math. Soc. (N.S.) \textbf{7} (1982), 287--330.

\bibitem{dB09}
M.~de~Bondt,
\emph{Homogeneous Keller maps},
PhD thesis, Radboud University Nijmegen, 2009.

\bibitem{dB15}
M.~de~Bondt,
\emph{Polynomials with constant Hessian determinants in dimension three},
J. Pure Appl. Algebra \textbf{219} (2015), no.~9, 3743--3754;
arXiv:1203.6605v3.  Theorem numbers are cited from the arXiv version.

\bibitem{CRS08}
C.~Ciliberto, F.~Russo and A.~Simis,
\emph{Homaloidal hypersurfaces and hypersurfaces with vanishing Hessian},
Adv. Math. \textbf{218} (2008), 1759--1805; arXiv:math/0701596v3.

\bibitem{G26}
M.~Gharahi,
\emph{On the Kronecker Products of Symmetric Persistent Tensors},
arXiv:2608.11182v2, 27 August 2026.

\bibitem{G26v1}
M.~Gharahi,
\emph{Kronecker Products of Symmetric Persistent Tensors},
arXiv:2608.11182v1, 11 August 2026.

\bibitem{GO25}
M.~Gharahi and G.~Ottaviani,
\emph{Symmetric Persistent Tensors and their Hessian},
arXiv:2510.07404v1, 2025.

\bibitem{GL24}
M.~Gharahi and V.~Lysikov,
\emph{Persistent Tensors and Multiqudit Entanglement Transformation},
Quantum \textbf{8} (2024), 1238.

\bibitem{J52}
N.~Jacobson,
\emph{Une g\'en\'eralisation du th\'eor\`eme d'Engel},
C. R. Acad. Sci. Paris \textbf{234} (1952), 679--681.

\bibitem{J62}
N.~Jacobson,
\emph{Lie Algebras},
Interscience Tracts in Pure and Applied Mathematics, No.~10,
Interscience Publishers, New York--London, 1962.

\bibitem{Kel39}
O.-H.~Keller,
\emph{Ganze Cremona-Transformationen},
Monatsh. Math. Phys. \textbf{47} (1939), 299--306.

\bibitem{MY26}
G.~Meng and L.~Yang,
\emph{A five-variable counterexample to the Hessian conjecture, and the
low-dimensional status of the Jacobian and Hessian conjectures},
arXiv:2607.22198v2, 2026.

\bibitem{Sh26}
Y.~Shitov,
\emph{Avoiding persistence in Kronecker products of tensors with GPT-5.5},
preprint, 2026, DOI 10.13140/RG.2.2.23549.32486.

\bibitem{Wang80}
S.~S.-S.~Wang,
\emph{A Jacobian criterion for separability},
J. Algebra \textbf{65} (1980), 453--494.

\end{thebibliography}
\end{document}